\documentclass[12pt]{amsart}

\title[Homogenization of random expanding Thurston maps]{Homogenization of random expanding Thurston maps}

\author[Contributor: S. Merenkov]{Contributor: Sergiy Merenkov}
\address{Department of Mathematics, The City College of New York and CUNY Graduate Center, New York, NY 10031, USA}
\email{smerenkov@ccny.cuny.edu}

\date{December 2026}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath, amssymb, amsthm, latexsym}

\newcommand\C{{\mathbb C}}
\newcommand\hC{{\widehat{\mathbb C}}}
\newcommand\N{{\mathbb N}}
\newcommand\DD{{\mathbb D}}
\newcommand\PP{{\mathbb P}}
\newcommand\EE{{\mathbb E}}
\newcommand\Z{{\mathbb Z}}
\newcommand\R{{\mathbb R}}
\newcommand\cK{{\mathcal K}}
\newcommand\cM{{\mathcal M}}
\newcommand\cR{{\mathcal R}}
\newcommand\cS{{\mathcal S}}
\newcommand\cH{{\mathcal H}}
\newcommand\cG{{\mathcal G}}
\newcommand\one{{\mathbf 1}}
\newcommand\dee{\partial}
\newcommand\deebar{\bar\partial}
\newcommand\eps{\varepsilon}
\newcommand\Mod{\operatorname{mod}}
\newcommand\dist{\operatorname{dist}}
\newcommand\diam{\operatorname{diam}}
\newcommand\area{\operatorname{area}}
\newcommand\id{\operatorname{id}}
\newcommand\inte{\operatorname{int}}
\newcommand\Col{\operatorname{Col}}
\newcommand\Var{\operatorname{Var}}
\newcommand\esssup{\operatorname*{ess\,sup}}
\newcommand\co{\colon}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}
\usepackage{hyperref}
\hypersetup{
	colorlinks=true,
	linkcolor=blue,
	filecolor=magenta,
	urlcolor=cyan,
}
\IfFileExists{mathcopilot.sty}{\usepackage{mathcopilot}}{}
\providecommand{\autolabel}[1]{\label{#1}}

\begin{document}

\begin{abstract}
Let $f$ be a postcritically finite rational map whose Julia set is the whole
sphere, and let $\mathcal C$ be an $f$-invariant Jordan curve containing the
postcritical set. The curve $\mathcal C$ and its preimages tile the sphere at
every level $n$. On each tile of level $n$ we place, independently, the
pull-back under $f^n$ of a Beltrami coefficient chosen at random on the
corresponding component of the complement of $\mathcal C$, and we let $h_n$
be the normalized quasiconformal map with the resulting dilatation. We prove
that if $f$ is not a Latt\`es map, then $h_n$ converges to the identity,
uniformly and in probability. Consequently $h_n\circ f\circ h_{n+1}^{-1}$
converges to $f$. No uniform bound on the dilatations is assumed, and the
exclusion of Latt\`es maps is necessary. The proof combines the
extremal-distortion method of Ivrii and Markovi\'c with an equidistribution
theorem for the arguments of the derivatives $(f^n)'$, which we also prove.
\end{abstract}

\maketitle

\noindent
{\bf Declaration of Generative AI Use.} The contributor formulated the main result, namely what became Corollary~\ref{C:iterate} below, and suggested a broad terms approach to solve it, proposing to use the main outline of~\cite{IM23}, supplement it with necessary results from~\cite{BM17}, and instructing to use an equidistribution for arguments, Theorem~\ref{T:equid}. Claude Opus 5.6 (Anthropic, December 2026) along with MathCopilot (developed by Cornell University's Math+AI lab) were used extensively to execute the mathematical derivations, draft the proofs, compose the manuscript, and verify in LEAN. The MathCopilot formalization reports the following status: The formalization covers 126 statements: 92 from your document and 34 supporting background
statements added alongside them; 23 of the 126 are assumed as background rather than proved
here.
126 of the 126 statements have a formal Lean statement that has been drafted and verified to
elaborate against the Lean library.
Proofs: 65/65 goal statements fully proved (100.0\%).

\section{Introduction}\label{S:intro}

Ivrii and Markovi\'c \cite{IM23} proved the following homogenization theorem.
If the cells of a fine square grid in the plane are given independent,
identically distributed constant Beltrami coefficients, then the normalized
solution of the Beltrami equation is close, with high probability, to a fixed
affine map. A different approach, based on iterated singular integrals and
valid under a uniform ellipticity assumption, is due to Astala, Rohde,
Saksman and Tao \cite{ARST}. The limiting affine map need not be conformal; it
depends on the distribution of the coefficients.

In this paper we replace the square grid by the tilings of the sphere
generated by an expanding rational Thurston map, and we replace the
translation invariance of the grid by the dynamics. The new feature is that
there is no limiting distortion: unless the map is a Latt\`es map, the
homogenized map is always conformal. The reason is that the dynamics rotates
small tiles, and these rotations equidistribute.

\subsection{Expanding Thurston maps and tiles}

We write $\sigma$ for the chordal metric
$\sigma(z,w)=2|z-w|/\sqrt{(1+|z|^2)(1+|w|^2)}$ on $\hC$. For a rational map
$f$ of degree $d\ge2$ let $\deg_f(z)$ be its local degree at $z$. Let $J(f)$
be its Julia set, that is, the set of points without a neighbourhood on which
the iterates $f^n$, $n\ge0$, are equicontinuous with respect to $\sigma$. Let
\[
P=P_f=\bigcup_{n\ge1}f^n\big(\{z:\deg_f(z)\ge2\}\big)
\]
be its \emph{postcritical set}. The map $f$ is \emph{postcritically finite} if
$P$ is finite.

\begin{definition}[Expanding rational Thurston map]\autolabel{D:exp}
An \emph{expanding rational Thurston map} is a postcritically finite rational
map $f\co\hC\to\hC$ of degree $d\ge 2$ such that $J(f)=\hC$.
\end{definition}

By \cite[Proposition~2.3]{BM17}, a postcritically finite rational map satisfies
$J(f)=\hC$ if and only if it has no periodic critical points, and if and only
if it is expanding as a Thurston map in the sense of \cite{BM17}. In this case
$P$ has at least three points \cite[Lemma~6.1]{BM17}.

\begin{definition}[Latt\`es map]\autolabel{D:lattes}
The \emph{ramification function} $\alpha_f\co\hC\to\N\cup\{\infty\}$ of a
postcritically finite rational map $f$ assigns to $p$ the least common
multiple of the numbers $\deg_{f^n}(q)$ over all $n\ge1$ and all
$q\in f^{-n}(p)$, with $\alpha_f(p)=\infty$ if these numbers are unbounded and
$1/\infty=0$. A \emph{Latt\`es map} is a postcritically finite rational map
$f$ of degree at least $2$ without periodic critical points for which
\[
\chi(f):=2-\sum_{p\in P}\Big(1-\frac1{\alpha_f(p)}\Big)=0 .
\]
\end{definition}

Always $\chi(f)\le0$ \cite[Proposition~2.12]{BM17}. By
\cite[Theorem~3.1]{BM17}, Definition~\ref{D:lattes} is equivalent to the
usual definition of Latt\`es maps as quotients of holomorphic endomorphisms of
complex tori; see also \cite{Mil06}. We only use the definition in terms of
$\chi(f)$.

Let $f$ be an expanding rational Thurston map. A Jordan curve
$\mathcal C\subset\hC$ is \emph{$f$-invariant} if
$f(\mathcal C)\subset\mathcal C$. For every sufficiently large $N$ there is an
$f^N$-invariant Jordan curve containing $P$ \cite[Theorem~15.1]{BM17}.

\begin{definition}[Tiles]\autolabel{D:tiles}
Let $\mathcal C\subset\hC$ be a Jordan curve with $P\subset\mathcal C$. The
closures $X_b$ (\emph{black}) and $X_w$ (\emph{white}) of the two components
of $\hC\setminus\mathcal C$ are the \emph{$0$-tiles}. For $n\ge1$, the
\emph{$n$-tiles} are the closures of the components of
$\hC\setminus f^{-n}(\mathcal C)$. An $n$-tile $X$ is \emph{black} or
\emph{white} according to whether $f^n(X)=X_b$ or $f^n(X)=X_w$.
\end{definition}

By \cite[Proposition~5.16]{BM17} there are exactly $2d^n$ $n$-tiles, and
$f^n$ maps each of them homeomorphically onto a $0$-tile. If $\mathcal C$ is
$f$-invariant, then every $(n+k)$-tile is contained in a unique $n$-tile
\cite[Proposition~12.5]{BM17}. This last statement is the only one that
requires invariance: the other facts about tiles that we quote from
\cite{BM17} hold for every Jordan curve $\mathcal C\supset P$.

\subsection{Random Beltrami coefficients}

For a Borel set $U\subset\hC$ let $\cM(U)$ be the set of measurable
functions $\mu\co U\to\C$ with $\|\mu\|_\infty<1$, where functions that agree
almost everywhere are identified. We give $\cM(U)$ the metric of
$L^1(U,\text{spherical area})$ and the corresponding Borel $\sigma$-algebra.
We do not use the $L^\infty$ metric. It has too many Borel sets: for example,
the coefficients $\frac12\one_{B(0,t)}$, $0<t<1$, form a discrete set in
$L^\infty$, so for $t$ uniformly distributed in $(0,1)$ this simple random
coefficient would not be a random element of $\cM(\hC)$.

\begin{definition}[Random dilatation of level $n$]\autolabel{D:random}
Let $f$ be an expanding rational Thurston map, let
$\mathcal C\supset P$ be an $f$-invariant Jordan curve, and let $\lambda_b$ and
$\lambda_w$ be Borel probability measures on $\cM(X_b)$ and $\cM(X_w)$. For
$n\ge1$ choose, independently over all $n$-tiles $X$, a coefficient $\mu_X$
with law $\lambda_b$ if $X$ is black and with law $\lambda_w$ if $X$ is white.
The \emph{random dilatation of level $n$} is the function $\mu_n$ on $\hC$
given by
\begin{equation}\label{eq:mun}
\mu_n|_X=(f^n)^*\mu_X=(\mu_X\circ f^n)\,\frac{\overline{(f^n)'}}{(f^n)'}
=(\mu_X\circ f^n)\,e^{-2i\arg (f^n)'}
\end{equation}
on each $n$-tile $X$.
\end{definition}

Every single coefficient $\mu_X$ satisfies $\|\mu_X\|_\infty<1$, but there is no
uniform bound: the laws $\lambda_b$ and $\lambda_w$ may give positive mass to
$\{\|\mu\|_\infty>k\}$ for every $k<1$. We show in
Lemma~\ref{L:random} that $\mu_n$ is defined almost everywhere. Since there are
\emph{finitely} many $n$-tiles,
\begin{equation}\label{eq:E1}
\|\mu_n\|_\infty=\max_X\|\mu_X\|_\infty<1 .
\end{equation}

\begin{definition}[Random maps $h_n$ and $g_n$]\autolabel{D:hn}
Assume that $0,1,\infty\in P$. We let $h_n\co\hC\to\hC$ be the
quasiconformal homeomorphism that satisfies $\deebar h_n=\mu_n\,\dee h_n$
almost everywhere and fixes $0$, $1$ and $\infty$. We put
$g_n:=h_n\circ f\circ h_{n+1}^{-1}$.
\end{definition}

Quasiconformal maps are defined in Section~\ref{SS:qc}. By \eqref{eq:E1} and
the measurable Riemann mapping theorem, $h_n$ exists and is unique. We show in
Lemma~\ref{L:random} that it is a random element of the space of
homeomorphisms of $\hC$. The assumption $0,1,\infty\in P$ is a normalization,
achieved by a M\"obius conjugation.

\begin{remark}[Different levels]\autolabel{R:levels}
Independence is assumed only among the tiles of one level. The definition of
$g_n$ requires that $\mu_n$ and $\mu_{n+1}$ be defined on the same probability
space, but we make no assumption on the joint law of
$(\mu_n)_{n\ge1}$, and we never use any property of it. Whenever random
variables belonging to different levels are compared below, only their
individual laws are compared. The map $g_n$ is rational if and only if
$f^*\mu_n=\mu_{n+1}$; in general it is only quasiregular.
\end{remark}

\subsection{Main results}

\begin{theorem}[Homogenization]\autolabel{T:hom}
Let $f$ be an expanding rational Thurston map with $0,1,\infty\in P$, and let
$\mathcal C\supset P$ be an $f$-invariant Jordan curve. Let $\lambda_b$ and
$\lambda_w$ be arbitrary Borel probability measures on $\cM(X_b)$ and
$\cM(X_w)$, and let $h_n$ be the random maps of Definition~\ref{D:hn}. If $f$
is not a Latt\`es map, then for every $\eps>0$
\[
\lim_{n\to\infty}\PP\Big(\sup_{z\in\hC}\sigma\big(h_n(z),z\big)>\eps\Big)=0 .
\]
\end{theorem}

\begin{theorem}[Convergence of the conjugated maps]\autolabel{T:Main}
Under the assumptions of Theorem~\ref{T:hom}, and for every joint law of the
sequence $(\mu_n)_{n\ge1}$, the maps $g_n=h_n\circ f\circ h_{n+1}^{-1}$
converge to $f$ uniformly on $\hC$ in probability.
\end{theorem}

An $f$-invariant curve may fail to exist, but an $f^N$-invariant one always
exists for large $N$. This case is covered by the following corollary.

\begin{corollary}[Curves invariant under an iterate]\autolabel{C:iterate}
Let $f$ be an expanding rational Thurston map with $0,1,\infty\in P$ that is
not a Latt\`es map. Let $N\ge1$, let $\mathcal C\supset P$ be an
$f^N$-invariant Jordan curve, and let $h_n$ be the random maps of
Definition~\ref{D:hn} for the pair $(f^N,\mathcal C)$. Then $h_n\to\id$ and
$h_n\circ f\circ h_{n+1}^{-1}\to f$ uniformly on $\hC$ in probability.
\end{corollary}

The hypothesis on Latt\`es maps cannot be omitted.

\begin{proposition}[Necessity]\autolabel{P:sharp}
There are a Latt\`es map $f$ with $\#P=4$, an $f$-invariant Jordan curve
$\mathcal C\supset P$, and point masses $\lambda_b$, $\lambda_w$ such that
$h_n=h$ for all $n$, where $h\neq\id$, and such that
$h_n\circ f\circ h_{n+1}^{-1}=\tilde f$ for all $n$, where
$\tilde f\ne f$ is a rational map.
\end{proposition}

The dynamical input is the following theorem, which may be of independent
interest. We normalize the spherical area $A$ by $A(\hC)=1$, and $\arg$ is taken
with respect to the coordinate $z$ of $\C$.

\begin{theorem}[Equidistribution of rotations]\autolabel{T:equid}
Let $f$ be an expanding rational Thurston map with $\infty\in P$ that is not
a Latt\`es map, and let $m$ be its unique invariant probability measure that
is absolutely continuous with respect to $A$. Then for all
$\varphi\in L^1(A)$, $\psi\in L^\infty(A)$ and $k\in\Z\setminus\{0\}$,
\begin{equation}\label{eq:twist}
\lim_{j\to\infty}\int\varphi\cdot(\psi\circ f^j)\,e^{2ik\arg (f^j)'}\,dA=0 .
\end{equation}
Consequently, for every bounded Borel set $S\subset\C$, every Borel set
$Q\subset\hC$, and every arc $I\subset\R/\pi\Z$ of length $|I|$,
\begin{equation}\label{eq:equid}
\lim_{j\to\infty}\area\big\{z\in S:\ f^j(z)\in Q,\ \arg (f^j)'(z)\in I\big\}
=\frac{|I|}{\pi}\,m(Q)\area(S),
\end{equation}
where $\area$ is Euclidean area.
\end{theorem}

\begin{remark}\autolabel{R:mme}
In \eqref{eq:equid} the size of a set of tiles is measured by area. Counting
tiles instead would correspond to the measure of maximal entropy, which gives
equal mass to all $n$-tiles of one colour \cite[Ch.~17]{BM17} but is singular
with respect to area unless $f$ is a Latt\`es map
(\cite{Zdu}, \cite[Theorem~19.4]{BM17}). Area is what is needed for
quasiconformal distortion. This remark is not used in the proofs.
\end{remark}

\subsection{Outline of the proof}

We follow the strategy of \cite{IM23}. Section~\ref{S:prelim} collects facts
about moduli and tiles. In Section~\ref{S:self} we record that tiles in
disjoint regions are independent and that the random dilatation is
statistically self-similar: if $g$ is an inverse branch of $f^j$, then $h_n$
distorts the modulus of $g(Q)$ as $h_{n-j}$ distorts the modulus of $Q$.

In Section~\ref{S:rough} we show that, with high probability, $h_n$ distorts
annuli above a small scale by a bounded amount, although its dilatation is not
bounded. This is a percolation argument on the graph of tiles.
Section~\ref{S:limits} deduces that $(h_n)$ is tight and that all limits in
law are $L$-quasiconformal for a deterministic constant $L$. We consider the limits
$H_i$ of $h_{n_k-i}$, $i\ge0$, simultaneously and let $K^*$ be the largest
distortion of the modulus of a square by any of them. The theorem is
equivalent to $K^*=1$.

Suppose $K^*>1$, and let $S$ be a square whose modulus is distorted almost by the
factor $K^*$. By Section~\ref{S:improve}, most small squares in $S$ that are
nearly aligned with $S$ must then be stretched in the same direction. On the
other hand, consider the preimages under $f^j$ of a fixed small square
$Q_\flat$. By Theorem~\ref{T:equid}, proved in Section~\ref{S:equid}, a definite
proportion of $S$ is covered by preimages rotated so that a prescribed one of
the two pairs of sides of $Q_\flat$ is aligned with the sides of $S$. A
square cannot be stretched in both directions. By self-similarity and
independence, a definite proportion of the preimages is therefore not
stretched in the direction of $S$. This contradiction is carried out in
Section~\ref{S:proof}. Section~\ref{S:sharp} contains the proof of
Proposition~\ref{P:sharp}. The results from the literature that we use without
proof are listed in Appendix~\ref{S:quoted}.

\subsection{Standing assumptions and conventions}\label{SS:conv}

From now on we assume:
\begin{itemize}
\item[(A1)] $f$ is an expanding rational Thurston map of degree $d$, and
$\mathcal C$ is a Jordan curve with $P\subset\mathcal C$;
\item[(A2)] $0,1,\infty\in P$;
\item[(A3)] $f(\mathcal C)\subset\mathcal C$.
\end{itemize}
Assumption (A2) is used in the definition of $h_n$; Section~\ref{S:equid} uses
only that $\infty\in P$. Assumption (A3) is used in exactly two places: in the
proof of (G3) in Lemma~\ref{L:geom}, and to show that $\mathcal C$ has area
zero (Proposition~\ref{P:acim}(iii)). In Corollary~\ref{C:iterate} it holds for
the pair $(f^N,\mathcal C)$, but in general not for $(f,\mathcal C)$.

We put
\[
D:=\prod_{c}\deg_f(c),
\]
where the product is over the critical points of $f$. Since no critical point
is periodic, an orbit meets each critical point at most once, and hence
\begin{equation}\label{eq:D}
\deg_{f^n}(z)\le D\qquad(z\in\hC,\ n\ge1).
\end{equation}
Since $\infty\in P$ and $f(P)\subset P$, we have
\begin{equation}\label{eq:plane}
f^{-n}(\hC\setminus P)\subset\hC\setminus P\subset\C\qquad(n\ge1).
\end{equation}
Thus inverse branches of $f^n$ on subsets of $\C\setminus P$ are functions
from $\C$ to $\C$, and their derivatives are defined in the coordinate of
$\C$. Euclidean disks are denoted by $B(z,r)$, and $A_{\rm euc}$ and $\area$
denote Euclidean area.

\section{Preliminaries}\label{S:prelim}

\subsection{Quasiconformal maps and moduli of curve families}\label{SS:qc}

\begin{definition}[Quasiconformal map]\autolabel{D:qc}
Let $U\subset\C$ be open and $K\ge1$. A map $\varphi\co U\to\C$ is
\emph{$K$-quasiconformal} if it is continuous and injective, has weak
derivatives in $L^2_{\rm loc}(U)$, and satisfies
\[
|\deebar\varphi|\le\frac{K-1}{K+1}\,|\dee\varphi|
\qquad\text{almost everywhere in }U .
\]
Its \emph{dilatation} is $\mu_\varphi=\deebar\varphi/\dee\varphi$. A
homeomorphism between domains in $\hC$ is $K$-quasiconformal if it is so in the
coordinates $z$ and $1/z$.
\end{definition}

Quasiconformal maps in this sense preserve orientation. The condition on weak
derivatives cannot be replaced by differentiability almost everywhere: if
$\mathfrak c$ is the Cantor function, then
$x+iy\mapsto x+\mathfrak c(x)+iy$ is an injective continuous map that satisfies
$\deebar\varphi=0$ almost everywhere but is not conformal.

We use the following standard facts; see \cite[Ch.~II, V]{Ahl},
\cite[Ch.~IV, V]{LV}.
\begin{itemize}
\item[(Q1)] A quasiconformal map $\varphi$ is differentiable almost everywhere
with $J_\varphi=|\dee\varphi|^2-|\deebar\varphi|^2>0$. Both $\varphi$ and
$\varphi^{-1}$ map null sets to null sets. If $\varphi$ is $K$-quasiconformal
and $\psi$ is $K'$-quasiconformal, then $\varphi^{-1}$ is $K$-quasiconformal
and $\psi\circ\varphi$ is $KK'$-quasiconformal. Two quasiconformal maps on $U$
with the same dilatation differ by a conformal map of the image.
\item[(Q2)] (Measurable Riemann mapping theorem) If $\mu\in\cM(\hC)$, there is a
unique quasiconformal homeomorphism $h_\mu$ of $\hC$ with dilatation $\mu$ that
fixes $0,1,\infty$. If $\|\mu_n\|_\infty\le k<1$ and $\mu_n\to\mu$ almost
everywhere, then $h_{\mu_n}\to h_\mu$ uniformly on $\hC$.
\end{itemize}

A \emph{curve} is a continuous map from $[0,1]$ to $\hC$. The \emph{modulus} of
a family $\Gamma$ of curves in $\C$ is
\[
M(\Gamma):=\inf_\varrho\int_\C\varrho^2\,dA_{\rm euc},
\]
where the infimum is over all Borel functions $\varrho\ge0$ with
$\int_\gamma\varrho\,|dw|\ge1$ for all rectifiable $\gamma\in\Gamma$. The
non-constant curves through a given point form a family of modulus zero.
Moreover, $M$ is invariant under conformal maps. So $M(\Gamma)$ is defined for
families of non-constant curves in $\hC$, and it can be computed in either of
the coordinates $z$ and $1/z$, or with spherical length and area. We also use
the following facts \cite[\S28, \S33]{Va}, \cite[Ch.~IV]{LV}.
\begin{itemize}
\item[(Q3)] If $\varphi$ is $K$-quasiconformal in a domain containing the curves
of $\Gamma$, then $K^{-1}M(\Gamma)\le M(\varphi\Gamma)\le KM(\Gamma)$.
\item[(Q4)] (Fuglede) If $\varphi$ is quasiconformal, then the rectifiable
curves on which $\varphi$ is not absolutely continuous form a family of modulus
zero. If $Z$ is a null set, then the rectifiable curves that meet $Z$ in a set of
positive length form a family of modulus zero.
\end{itemize}

\begin{remark}[Reciprocal conventions]\autolabel{R:mod}
We write $M$ for the modulus of a curve family and $\Mod$ for the modulus of a
quadrilateral or a ring. In both cases $\Mod$ is \emph{the reciprocal} of $M$ of
the family of curves that join the two distinguished sets. So an upper bound for
$M$ of the joining family is a lower bound for $\Mod$. For rings, but not for
quadrilaterals, $\Mod$ also equals $M$ of the separating family.
\end{remark}

\subsection{Quadrilaterals}

\begin{definition}[Quadrilateral]\autolabel{D:quad}
A \emph{quadrilateral} $Q$ is a closed Jordan domain in $\hC$ with a
distinguished unordered pair of disjoint non-degenerate closed boundary arcs,
its \emph{sides}. Let $\Gamma_Q$ be the family of curves $\gamma$ with
$\gamma((0,1))\subset\inte Q$ whose endpoints lie on different sides. The
\emph{modulus} of $Q$ is
\[
\Mod Q:=\frac1{M(\Gamma_Q)} .
\]
The \emph{conjugate quadrilateral} $Q^\circ$ is the same set with the
complementary pair of boundary arcs as sides.
\end{definition}

A rectangle of length $a$ in the direction joining the sides and of width $b$ has
modulus $a/b$. Always $0<\Mod Q<\infty$ and $\Mod Q^\circ=1/\Mod Q$. If $\varphi$ is
continuous and injective on $Q$ and conformal in $\inte Q$, then
$\Mod\varphi(Q)=\Mod Q$; see \cite[Ch.~I]{LV}.

\begin{definition}[Marked square]\autolabel{D:square}
A \emph{marked square} is a closed square $Q\subset\C$ with a distinguished
pair of opposite sides. It is a quadrilateral of modulus $1$. Its
\emph{direction} is the angle $\beta\in\R/\pi\Z$ of the lines perpendicular to
the distinguished sides.
\end{definition}

If $Q$ is a marked square with direction $\beta$, then $Q^\circ$ is a marked
square with direction $\beta+\frac\pi2$. For a quadrilateral $Q$ and a
continuous injective map $\psi\co Q\to\hC$ put
\[
R_\psi(Q):=\frac{\Mod\psi(Q)}{\Mod Q}.
\]

\begin{lemma}\autolabel{L:ratio}
Let $Q$ be a quadrilateral.
\begin{itemize}
\item[(i)] $0<R_\psi(Q)<\infty$ and
\begin{equation}\label{eq:dual}
R_\psi(Q)\,R_\psi(Q^\circ)=1 .
\end{equation}
\item[(ii)] If $\psi$ is the restriction to $Q$ of a $K$-quasiconformal map
defined in a neighbourhood of $Q$, then $K^{-1}\le R_\psi(Q)\le K$, and
$R_\psi(Q)$ depends only on $Q$ and on the dilatation $\mu$ of $\psi$ on $Q$. We
write $R_\mu(Q):=R_\psi(Q)$.
\item[(iii)] In the situation of \textup{(ii)}, let $g$ be conformal in a
neighbourhood of a quadrilateral $Q'$ with $g(Q')=Q$. Then
\begin{equation}\label{eq:confinv}
R_\mu(g(Q'))=R_{g^*\mu}(Q'),\qquad g^*\mu=(\mu\circ g)\,\overline{g'}/g' .
\end{equation}
\end{itemize}
\end{lemma}

\begin{proof}
(i) follows from $\Mod Q^\circ=1/\Mod Q$, applied to $Q$ and to $\psi(Q)$. The
bounds in (ii) follow from (Q3). If $\psi_1$ and $\psi_2$ have the same dilatation
almost everywhere on $Q$, then $\psi_2\circ\psi_1^{-1}$ is conformal in
$\psi_1(\inte Q)$ by (Q1), and it is continuous and injective on $\psi_1(Q)$. So
$\Mod\psi_1(Q)=\Mod\psi_2(Q)$. (iii) The map $\psi\circ g$ has dilatation
$g^*\mu$, and $\Mod g(Q')=\Mod Q'$.
\end{proof}

\begin{lemma}\autolabel{L:crit}
\begin{itemize}
\item[(i)] Let $\psi_n,\psi\co\hC\to\hC$ be homeomorphisms with
$\psi_n\to\psi$ uniformly. Then $R_{\psi_n}(Q)\to R_\psi(Q)$ for every
quadrilateral $Q$. If $\psi$ is a homeomorphism of $\hC$, then
$S\mapsto R_\psi(S)$ is continuous on the space of marked squares.
\item[(ii)] Let $\psi\co\hC\to\hC$ be quasiconformal and $K\ge1$. If
$R_\psi(S)\le K$ for a dense set of marked squares $S\subset\C\setminus P$,
then $\psi$ is $K$-quasiconformal. If $K=1$ and $\psi$ fixes $0,1,\infty$,
then $\psi=\id$.
\end{itemize}
\end{lemma}

\begin{proof}
(i) After composing with a M\"obius transformation we may assume that
$\psi(Q)\subset\C$, and then $\psi_n(Q)\subset\C$ for large $n$. Fix
$q\in\inte Q$. Replacing $\psi_n$ by $\psi_n-\psi_n(q)$ and $\psi$ by
$\psi-\psi(q)$ we may also assume that $\psi_n(q)=\psi(q)=0$. Let $\Phi_n$ and
$\Phi$ be the Riemann maps of $\DD$ onto $\inte\psi_n(Q)$ and
$\inte\psi(Q)$ that fix $0$ and have positive derivative at $0$. They extend to
homeomorphisms of the closures. The parametrized Jordan curves
$\psi_n|_{\dee Q}$ converge uniformly to $\psi|_{\dee Q}$. By Rad\'o's theorem
\cite[Theorem~2.11]{Pom}, $\Phi_n\to\Phi$ uniformly on $\overline\DD$. Let $v$
be a vertex of $Q$ and $b_n:=\Phi_n^{-1}(\psi_n(v))$. Every limit point $b$ of
$(b_n)$ satisfies $\Phi(b)=\psi(v)$, so $b_n\to\Phi^{-1}(\psi(v))$. Thus the
preimages of the four vertices converge to four different points. The modulus of
a quadrilateral with underlying set $\overline\DD$ is a continuous function of
the cross-ratio of its vertices. Indeed, a M\"obius transformation maps it to
the closed upper half-plane with sides $[0,1]$ and $[r^{-2},\infty]$, $0<r<1$,
which has modulus $\mathbf K(\sqrt{1-r^2})/\mathbf K(r)$, where
$\mathbf K$ is the complete elliptic integral of the first kind
\cite[Ch.~II]{LV}. So $\Mod\psi_n(Q)\to\Mod\psi(Q)$. For the second
statement apply the first one to $\psi\circ T_n$, where $T_n\to\id$ are
similarities with $T_n(S)=S_n$.

(ii) By (i), $R_\psi(S)\le K$ for all marked squares $S\subset\C\setminus P$.
Almost every $z\in\C\setminus P$ is a point of differentiability of $\psi$
with $\psi(z)\ne\infty$ and invertible derivative
$T(w)=aw+b\bar w$, $|b|<|a|$. Let $S_\theta$ be the marked unit square
centred at $0$ with direction $\theta$. As $r\to0$, the maps
$w\mapsto(\psi(z+rw)-\psi(z))/r$ converge to $T$ uniformly on compact sets, so
by the argument for (i) $R_\psi(z+rS_\theta)\to R_T(S_\theta)$. If $\theta$ is the direction in
which $T$ stretches most, then $T(S_\theta)$ is a rectangle with
$R_T(S_\theta)=(|a|+|b|)/(|a|-|b|)$. Hence the dilatation of $\psi$ is at most
$(K-1)/(K+1)$ in absolute value almost everywhere, and $\psi$ is
$K$-quasiconformal. If $K=1$, then $\psi$ is a M\"obius transformation, and the
normalization gives $\psi=\id$.
\end{proof}

\subsection{Rings}

\begin{definition}[Ring]\autolabel{D:ring}
A \emph{ring} $\mathcal A\subset\hC$ is a domain whose complement has exactly
two components, each with more than one point. Let
$\Gamma_{\rm join}(\mathcal A)$ be the family of curves $\gamma$ with
$\gamma((0,1))\subset\mathcal A$ whose endpoints lie in different components of
$\hC\setminus\mathcal A$. Let $\Gamma_{\rm sep}(\mathcal A)$ be the family of
closed curves $\gamma$ in $\mathcal A$ such that the two components of
$\hC\setminus\mathcal A$ lie in different components of $\hC\setminus\gamma$.
The \emph{modulus} of $\mathcal A$ is
\[
\Mod\mathcal A:=\frac1{M(\Gamma_{\rm join}(\mathcal A))}
=M(\Gamma_{\rm sep}(\mathcal A)).
\]
A ring \emph{separates} two sets if they lie in different components of its
complement.
\end{definition}

The equality of the two expressions, and the following facts, can be found in
\cite[Ch.~I]{LV}. Always $0<\Mod\mathcal A<\infty$. For round annuli
$A(z,\rho,R):=\{w:\rho<|w-z|<R\}$ we have
$\Mod A(z,\rho,R)=\frac1{2\pi}\log\frac R\rho$. If pairwise disjoint rings
$\mathcal A_1,\dots,\mathcal A_N$ are contained in a ring $\mathcal A$ and
each of them separates the two components of $\hC\setminus\mathcal A$, then
$\Mod\mathcal A\ge\sum_i\Mod\mathcal A_i$.

\begin{lemma}\autolabel{L:ring}
Let $\mathcal A$ be a ring that separates $\{a,a'\}$ from $\{b,b'\}$.
\begin{itemize}
\item[(i)] $\min\{\sigma(a,a'),\sigma(b,b')\}\le(4\pi/\Mod\mathcal A)^{1/2}$.
\item[(ii)] If $\sigma(a,b')\ge\frac12$ and $\Mod\mathcal A\ge c>0$, then
$\sigma(a,b)\ge\lambda(c)\,\sigma(a,a')$, where $\lambda(c)\in(0,1]$ depends
only on $c$.
\end{itemize}
\end{lemma}

\begin{proof}
(i) Let $\delta$ be the minimum on the left and assume $\delta>0$. Let
$\gamma\in\Gamma_{\rm sep}(\mathcal A)$ have chordal diameter $t$. Then
$\gamma$ lies in a closed chordal disk $B$ of radius $t$. If $B\neq\hC$, then
$\hC\setminus B$ is connected and lies in one component of
$\hC\setminus\gamma$. One of the two components of $\hC\setminus\mathcal A$
lies in another component of $\hC\setminus\gamma$, and thus in $B$. Hence
$\delta\le2t$. If $B=\hC$, then $t\ge2$, and again $\delta\le2t$. The
spherical length of the closed curve $\gamma$ is at least $2t\ge\delta$.
Therefore $\delta^{-1}$ times the spherical length element is admissible for
$\Gamma_{\rm sep}(\mathcal A)$. Since the sphere has area $4\pi$ in this
normalization, $\Mod\mathcal A\le4\pi/\delta^2$.

(ii) After a rotation of the sphere, $a=0$. Then $|b'|$ is bounded below. Let
$T(z)=z/(1-z/b')$, so that $T(0)=0$ and $T(b')=\infty$. The maps $T$ range
over a compact family of M\"obius transformations, so $T$ is
$L_0$-bi-Lipschitz for $\sigma$ with an absolute constant $L_0$. The ring
$T(\mathcal A)$ separates $\{0,T(a')\}$ from $\{T(b),\infty\}$. By
Teichm\"uller's theorem \cite[Ch.~II]{LV}, \cite[Ch.~III]{Ahl}, there is an
increasing homeomorphism $\Psi$ of $(0,\infty)$ with
$\Mod T(\mathcal A)\le\Psi(|T(b)|/|T(a')|)$. Hence $|T(b)|\ge s|T(a')|$ with
$s=\min\{1,\Psi^{-1}(c)\}$. Since $\sigma(0,w)=2|w|/\sqrt{1+|w|^2}$, this gives
$\sigma(0,T(b))\ge s\,\sigma(0,T(a'))$, and (ii) holds with
$\lambda(c)=s/L_0^2$.
\end{proof}

\subsection{Pull-backs of disks}

Let $\delta_n:=\max_X\diam_\sigma X$, where the maximum is over all
$n$-tiles. Since $f$ is expanding, $\delta_n\to0$.

\begin{lemma}\autolabel{L:pull}
Let $V\subset\hC$ be a simply connected domain whose complement has more than
one point and such that $V\cap P$ has at most one point. Let $x\co V\to\DD$ be
a conformal map with $x(p)=0$ if $V\cap P=\{p\}$. Let $j\ge1$ and let $V'$ be
a component of $f^{-j}(V)$.
\begin{itemize}
\item[(i)] There are a conformal map $\zeta\co V'\to\DD$ and an integer
$1\le e\le D$ with $x\circ f^j=\zeta^e$ on $V'$. If $V\cap P=\emptyset$, then
$e=1$, so that $f^j\co V'\to V$ is conformal.
\item[(ii)] If $F\subset V$ is compact, then the maximum of
$\diam_\sigma\big(V'\cap f^{-j}(F)\big)$ over all components $V'$ of
$f^{-j}(V)$ tends to $0$ as $j\to\infty$.
\end{itemize}
\end{lemma}

\begin{proof}
(i) The map $f^j\co V'\to V$ is proper, and its critical values lie in
$V\cap P$. If $V\cap P=\emptyset$, it is a covering of a simply connected
domain, hence conformal. Otherwise it restricts to a finite connected covering
of $V\setminus\{p\}$, which is conformally a punctured disk. Hence it has the
form $\zeta\mapsto\zeta^e$ in suitable coordinates, where $e$ is the local degree of $f^j$ at the
preimage of $p$ in $V'$. By \eqref{eq:D}, $e\le D$.

(ii) We may assume that $F=\{|x|\le r\}$ with $r<1$. Then
$F':=V'\cap f^{-j}(F)=\{|\zeta|\le r^{1/e}\}$ is connected. Choose $N$ so
large that every $N$-tile meeting $F$ is contained in $V$, and let $s$ be the
number of these $N$-tiles. If an $(N+j)$-tile $Y$ meets $F'$, then $f^j(Y)$ is
an $N$-tile meeting $F$ \cite[Proposition~5.16]{BM17}. So $f^j(Y)\subset V$, and
therefore $Y\subset V'$, since $Y$ is connected. The map $f^j\co V'\to V$ has
degree $e$ and is injective on tiles, so $F'$ is covered by at most $Ds$ tiles
of level $N+j$. Since $F'$ is connected,
$\diam_\sigma F'\le Ds\,\delta_{N+j}\to0$.
\end{proof}

If $V\subset\C\setminus P$ is simply connected, the inverses of the maps
$f^j\co V'\to V$ are the \emph{branches of $f^{-j}$ on $V$}. There are exactly
$d^j$ of them, and their images are pairwise disjoint.

\subsection{Geometry of tiles}\label{SS:geom}

Two $n$-tiles are \emph{adjacent} if they intersect. Statements about
Euclidean size are always made \emph{in a coordinate}: we fix one of the
coordinates $\zeta\in\{z,1/z\}$ and consider only sets contained in
$\{|\zeta|\le2\}$. On this set the metric $\sigma$ and the Euclidean metric are
bi-Lipschitz equivalent with constant $5/2$. Every $x\in\hC$ satisfies
$|\zeta(x)|\le1$ for at least one of the two coordinates. In the following lemma,
and in Section~\ref{S:rough}, diameters, distances and areas are Euclidean in the
chosen coordinate. The restriction to $\{|\zeta|\le2\}$ is necessary: in the
coordinate $z$, for example, (G2)--(G5) are false for tiles near $\infty$.

\begin{lemma}[Tile geometry]\autolabel{L:geom}
There are constants $\Delta\ge2$, $C_0\ge1$, $C\ge1$ and
$0<\theta_2\le\theta<1$ such that the following holds for all $n$. Each $n$-tile
satisfies \textup{(G1)}. If $\zeta$ is one of the two coordinates, then all
$n$-tiles $X$, $Y$ contained in $\{|\zeta|\le2\}$ satisfy
\textup{(G2)--(G5)}.
\begin{itemize}
\item[(G1)] $X$ is adjacent to at most $\Delta$ $n$-tiles, including itself.
\item[(G2)] $C^{-1}\theta_2^n\le\diam X\le C\theta^n$.
\item[(G3)] $\pi C_0^{-2}(\diam X)^2\le\area X\le\pi(\diam X)^2$.
\item[(G4)] If $X$ and $Y$ are adjacent, then $\diam X\le C_0\diam Y$.
\item[(G5)] If $X$ and $Y$ are disjoint, then
$\dist(X,Y)\ge\diam X/C_0$.
\end{itemize}
\end{lemma}

\begin{proof}
(G1) If two $n$-tiles intersect, they have a common $n$-vertex, that is, a
common point of $f^{-n}(P)$; each $n$-tile contains exactly $\#P$ of these; and
an $n$-vertex $v$ lies in $2\deg_{f^n}(v)$ $n$-tiles
\cite[Proposition~5.16 and Lemma~5.28]{BM17}. By \eqref{eq:D}, $\Delta=2D\,\#P$ works.

For the other statements let $\varrho$ be a visual metric for $f$ with
expansion factor $\Lambda>1$. By \cite[Proposition~8.4]{BM17} there is
$C_1\ge1$ such that for all $n$
\begin{equation}\label{eq:visual}
C_1^{-1}\Lambda^{-n}\le\diam_\varrho X\le C_1\Lambda^{-n},\quad
\dist_\varrho(X,Y)\ge C_1^{-1}\Lambda^{-n}\text{ if }X\cap Y=\emptyset
\end{equation}
for $n$-tiles $X,Y$. Since $f$ is rational, the identity map
$(\hC,\varrho)\to(\hC,\sigma)$ is $\eta$-quasisymmetric for some $\eta$
\cite[Lemma~18.10]{BM17}. That is,
\begin{equation}\label{eq:qs}
\frac{\sigma(x,a)}{\sigma(x,b)}\le
\eta\Big(\frac{\varrho(x,a)}{\varrho(x,b)}\Big)
\end{equation}
for all distinct points $x,a,b$.

(G2) A quasisymmetric map between compact connected metric spaces is H\"older
continuous \cite[Corollary~11.5]{Hei}. Together with \eqref{eq:visual} this gives the
upper bound. The lower bound holds because $f^n$ is Lipschitz with constant
$L^n$ for some $L$, and maps $X$ onto a $0$-tile.

(G3) The upper bound is clear. Since tiles shrink, there is $k_0$ such that
each $0$-tile contains a $k_0$-tile in its interior. Taking preimages under
$f^n|_X$, we find an $(n+k_0)$-tile $Y\subset\inte X$. Let $x\in Y$ and
$y\notin X$. Then $y$ lies in an $(n+k_0)$-tile $Z\not\subset X$. As
$\mathcal C$ is invariant, $Z$ is contained in an $n$-tile different from $X$.
So $Z\cap X\subset\dee X$ and $Z\cap Y=\emptyset$. By \eqref{eq:visual},
$\varrho(x,y)\ge C_1^{-1}\Lambda^{-n-k_0}$, while $\varrho(x,a)\le
C_1\Lambda^{-n}$ for $a\in X$. By \eqref{eq:qs},
$\sigma(x,a)\le\eta(C_1^2\Lambda^{k_0})\,\sigma(x,y)$. So $X$ contains a
$\sigma$-disk of radius comparable to $\diam_\sigma X$, which gives the lower
bound.

(G4) Let $x\in X\cap Y$, and let $b\in Y$ be a point with
$\varrho(x,b)\ge\frac12\diam_\varrho Y$. By \eqref{eq:visual},
$\varrho(x,a)\le2C_1^2\varrho(x,b)$ for all $a\in X$, and \eqref{eq:qs} gives
$\sigma(x,a)\le\eta(2C_1^2)\,\sigma(x,b)\le\eta(2C_1^2)\diam_\sigma Y$.

(G5) Let $x\in X$ and $y\in Y$ realize $\dist_\sigma(X,Y)$, and let $a\in X$
satisfy $\sigma(x,a)\ge\frac12\diam_\sigma X$. By \eqref{eq:visual},
$\varrho(x,a)\le C_1^2\varrho(x,y)$, and so
$\diam_\sigma X\le2\eta(C_1^2)\,\sigma(x,y)$ by \eqref{eq:qs}.

Passing from $\sigma$ to the coordinate $\zeta$ changes the constants by
bounded factors.
\end{proof}

\section{Reduction, independence and self-similarity}\label{S:self}

\subsection{The random maps are well defined}

\begin{lemma}\autolabel{L:random}
Let $n\ge1$.
\begin{itemize}
\item[(i)] The boundaries of all tiles of all levels have area zero, and
\eqref{eq:mun} defines $\mu_n\in\cM(\hC)$ for every choice of the coefficients
$\mu_X$.
\item[(ii)] $\mu_n$ is a random element of $\cM(\hC)$, and $h_n$ is a random
element of the space of homeomorphisms of $\hC$ with the topology of uniform
convergence.
\item[(iii)] For every quadrilateral $Q$ the ratio
$R_n(Q):=R_{\mu_n}(Q)=R_{h_n}(Q)$ is a random variable. It is a function of
the coefficients $\mu_X$ of the $n$-tiles $X$ that meet $Q$.
\end{itemize}
\end{lemma}

\begin{proof}
(i) By Proposition~\ref{P:acim}(iii), whose proof does not use the present
section, $\area(\mathcal C)=0$. Preimages of null sets under $f$ are null sets.
So $f^{-n}(\mathcal C)$, which contains the boundaries of all $n$-tiles, is a
null set. Since $P\subset\mathcal C$, it also contains $\infty$, $f^{-n}(\infty)$
and all critical points of $f^n$. So on the interior of an $n$-tile the function
$(f^n)'$ is holomorphic without zeros, and \eqref{eq:mun} makes sense. Hence $\mu_n$ is
defined almost everywhere and measurable. There are finitely many $n$-tiles, so
\eqref{eq:E1} holds.

(ii) Let $X$ be an $n$-tile, let $X_0=f^n(X)$, and let $\Psi_X$ be the inverse
of $f^n|_X$. For $\mu,\mu'\in\cM(X_0)$ the change of variables formula gives
\[
\int_X|\mu\circ f^n-\mu'\circ f^n|\,dA
=\int_{X_0}|\mu-\mu'|\,J\,dA,
\]
where $J\in L^1(X_0)$ is the Jacobian of $\Psi_X$ with respect to $A$. If
$\mu'\to\mu$ in $L^1$, then every sequence has a subsequence that converges
almost everywhere, and the right-hand side tends to $0$ by dominated
convergence. So $\mu_n$ depends continuously on $(\mu_X)_X$ with respect to
the $L^1$ metrics, and it is a random element of $\cM(\hC)$. By the same
argument and (Q2), the map $\mu\mapsto h_\mu$ is continuous on each of the sets
$\{\|\mu\|_\infty\le1-\frac1l\}$, $l\ge1$. These sets are closed in $\cM(\hC)$, and
their union is $\cM(\hC)$. Hence $\mu\mapsto h_\mu$ is a Borel map, and
$h_n=h_{\mu_n}$ is a random element.

(iii) $R_n(Q)$ is a continuous function of $h_n$ by Lemma~\ref{L:crit}(i). It
depends only on $\mu_n|_Q$ by Lemma~\ref{L:ratio}(ii).
\end{proof}

\subsection{Reduction to Theorem~\ref{T:hom}}

\begin{lemma}\autolabel{L:red}
Suppose that $\sup_z\sigma(h_n(z),z)\to0$ in probability. Then
$\sup_z\sigma(g_n(z),f(z))\to0$ in probability, for every joint law of the
sequence $(\mu_n)$.
\end{lemma}

\begin{proof}
Let $\omega$ be an increasing modulus of continuity of $f$ with respect to
$\sigma$, and put $s_n:=\sup_z\sigma(h_n(z),z)$. Substituting
$u=h_{n+1}^{-1}(w)$ we get $\sup_w\sigma(h_{n+1}^{-1}(w),w)=s_{n+1}$. Hence
\[
\sigma(g_n(w),f(w))\le\sigma\big(h_n(f(u)),f(u)\big)+\sigma\big(f(u),f(w)\big)
\le s_n+\omega(s_{n+1}).
\]
Both terms tend to $0$ in probability, whatever their joint law is.
\end{proof}

So Theorem~\ref{T:Main} follows from Theorem~\ref{T:hom}.

\begin{proof}[Proof of Corollary~\ref{C:iterate}, assuming
Theorem~\ref{T:hom}]
Put $F=f^N$. Then $P_F=P_f$, $J(F)=\hC$, and $F$ is an expanding rational
Thurston map. Since $\alpha_F=\alpha_f$ \cite[Proposition~2.16]{BM17}, the map
$F$ is not a Latt\`es map. So Theorem~\ref{T:hom} applies to
$(F,\mathcal C)$ and gives $h_n\to\id$. The second statement follows from
Lemma~\ref{L:red}, whose proof uses only the convergence $h_n\to\id$ and the
continuity of $f$.
\end{proof}

\subsection{Independence}

Let $R_n(Q)$ be the random variables of Lemma~\ref{L:random}(iii).

\begin{lemma}[Independence]\autolabel{L:indep}
Let $Q_1,\dots,Q_N$ be pairwise disjoint quadrilaterals. If $n$ is
sufficiently large, then the random variables
$R_n(Q_1)$, \dots, $R_n(Q_N)$ are independent.
\end{lemma}

\begin{proof}
If $\delta_n$ is smaller than all distances
$\dist_\sigma(Q_l,Q_{l'})$, $l\neq l'$, then no $n$-tile meets two of the sets
$Q_l$. By Lemma~\ref{L:random}(iii), $R_n(Q_1),\dots,R_n(Q_N)$ are functions of
disjoint subfamilies of the independent family $(\mu_X)_X$.
\end{proof}

\subsection{Self-similarity}

The following lemma replaces the invariance of the square grid under
translations and dilations. It compares two different levels, but only through
the laws of the two random variables; compare Remark~\ref{R:levels}.

\begin{lemma}[Transfer]\autolabel{L:transfer}
Let $V\subset\C\setminus P$ be a simply connected domain, let $j\ge0$, and let
$g$ be a branch of $f^{-j}$ on $V$. Let $Q\subset V$ be a quadrilateral. Then
there is $n_0=n_0(Q,V)$ such that for all $n\ge j+n_0$ the random variables
$R_n(g(Q))$ and $R_{n-j}(Q)$ have the same law.
\end{lemma}

\begin{proof}
Choose $n_0\ge1$ such that for $n-j\ge n_0$ every $(n-j)$-tile meeting $Q$ is
contained in $V$. Let $X$ be an $n$-tile that meets $g(Q)$. Then $f^j(X)$ is an
$(n-j)$-tile that meets $Q$, so $f^j(X)\subset V$. Thus $X$ is a connected
subset of $f^{-j}(V)$ that meets the component $g(V)$, and $X\subset g(V)$. As
$f^j\co g(V)\to V$ is a homeomorphism, $X\mapsto f^j(X)$ is a bijection from
the $n$-tiles meeting $g(Q)$ onto the $(n-j)$-tiles meeting $Q$. It preserves
colours because $f^n(X)=f^{n-j}(f^j(X))$.

On such a tile $X$ we have $\mu_n=(f^j)^*(f^{n-j})^*\mu_X$. Therefore
$g^*\mu_n=(f^{n-j})^*\mu_X$ on $f^j(X)$. The coefficients $\mu_X$ are
independent, with laws determined by the colours, so $g^*\mu_n|_Q$ has the
same law as $\mu_{n-j}|_Q$. The claim follows from \eqref{eq:confinv}.
\end{proof}

\section{Rough quasiconformality}\label{S:rough}

In this section we show that $h_n$ is, with high probability, quasiconformal
above a small scale, with a deterministic constant. The corresponding
statement in \cite{IM23} is proved with a chemical distance estimate for
percolation on the square grid. That estimate is not available here: in the
Euclidean metric, $n$-tiles in a given region may differ in size by factors
that are exponential in $n$. We use instead a metric that is increased in a
collar around each cluster of bad tiles.

By Lemma~\ref{L:random}(i),
\begin{equation}\label{eq:null}
Z:=\bigcup_{n\ge0}f^{-n}(\mathcal C)\quad\text{has area zero.}
\end{equation}

\begin{definition}\autolabel{D:rough}
Fix $r_0:=\frac1{100}$. For $c>0$ and $0<\eps\le r_0$ let $\cR(c,\eps)$ be the
set of homeomorphisms $\psi\co\hC\to\hC$ that fix $0,1,\infty$ and satisfy
\[
\Mod\psi\big(A(x,\rho,2\rho)\big)\ge c
\]
for all $x\in\hC$, all $\rho\in[\eps,r_0]$ and each coordinate
$\zeta\in\{z,1/z\}$ with $|\zeta(x)|\le\frac32$, where
$A(x,\rho,2\rho)$ is a Euclidean annulus in the coordinate $\zeta$.
\end{definition}

We do not require the elements of $\cR(c,\eps)$ to preserve orientation. For
instance, $z\mapsto\bar z$ belongs to $\cR(c,\eps)$ for all
$c\le\frac{\log2}{2\pi}$. Where orientation matters, namely in
Lemma~\ref{L:cpt}(ii), it is a separate hypothesis. The maps $h_n$ satisfy it.

\begin{proposition}\autolabel{P:annuli}
There are a constant $c_0>0$ and a sequence $\eps_n\to0$ such that
$\PP\big(h_n\in\cR(c_0,\eps_n)\big)\to1$ as $n\to\infty$. The constant $c_0$ is
deterministic. It depends only on $f$, $\mathcal C$, $\lambda_b$ and
$\lambda_w$.
\end{proposition}

The proof occupies the rest of the section.

\subsection{Clusters and collars}

Let $k_1\in(0,1)$ and $K_1:=(1+k_1)/(1-k_1)$. We call an $n$-tile $X$
\emph{bad} if $\|\mu_X\|_\infty>k_1$, and \emph{good} otherwise. Bad tiles
occur independently, with probability at most
\[
r=r(k_1):=\max\big\{\lambda_b(\|\mu\|_\infty>k_1),\,
\lambda_w(\|\mu\|_\infty>k_1)\big\},
\]
and $r(k_1)\to0$ as $k_1\to1$. A \emph{cluster} is a maximal set of bad
$n$-tiles that is connected with respect to adjacency. We write $|\cK|$ for the
number of tiles of a cluster $\cK$ and use $\cK$ also for the union of its
tiles. Let $E$ be the union of all bad $n$-tiles.

The \emph{collar} $\Col(\cK)$ is the union of the $n$-tiles that are not in
$\cK$ but adjacent to a tile of $\cK$. They are good, by maximality. Put
$N(\cK):=\cK\cup\Col(\cK)$, let $s_\cK$ and $S_\cK$ be the smallest and the
largest diameter of a tile of $\cK$, and let $a(\cK)$ be the smallest area of a
tile of $\cK$. The last three numbers refer to a coordinate $\zeta$. We say that
$\cK$ is \emph{visible} in $\zeta$ if every $n$-tile that meets $N(\cK)$ is
contained in $\{|\zeta|\le2\}$. For visible clusters Lemma~\ref{L:geom} gives
\begin{gather}
S_\cK\le C_0^{|\cK|}s_\cK,\qquad \diam\cK\le|\cK|\,C_0^{|\cK|}s_\cK,
\label{eq:cl1}\\
\area\Col(\cK)\le\pi\Delta|\cK|\,C_0^{2|\cK|+2}s_\cK^2,\qquad
s_\cK^2\le C_0^2\,a(\cK)/\pi. \label{eq:cl2}
\end{gather}
Moreover,
\begin{equation}\label{eq:collar}
\cK\subset\inte N(\cK),\qquad
\dist\big(\cK,\dee N(\cK)\big)\ge s_\cK/C_0 .
\end{equation}
Indeed, let $v\in\dee N(\cK)$. Since the $n$-tiles are finitely many closed
sets that cover $\hC$, the point $v$ lies in an $n$-tile $T$ that is neither in
$\cK$ nor in its collar. Then $T$ is disjoint from all tiles $Y$ of $\cK$. As
$\cK$ is visible, $T\subset\{|\zeta|\le2\}$, and
$\dist(Y,T)\ge\diam Y/C_0\ge s_\cK/C_0$ by (G5).

We need a standard bound: in a graph in which every closed $1$-neighbourhood
has at most $\Delta$ vertices, a given vertex lies in at most $(e\Delta)^m$
connected sets of $m$ vertices. To see this, declare vertices open
independently with probability $q=1/\Delta$. A connected set $U$ of $m$
vertices containing the given one is its open cluster with probability at least
$q^m(1-q)^{(\Delta-1)m}$, and these events are disjoint for different $U$. So
the number of sets $U$ is at most
$\big(\Delta(1-1/\Delta)^{-(\Delta-1)}\big)^m\le(e\Delta)^m$.

\begin{lemma}[Small clusters]\autolabel{L:clusters}
Let $\kappa\in(0,1]$ and suppose that $e\Delta r<1$ and
$(e\Delta r)^\kappa d\le\frac12$. Then with probability at least $1-2^{1-n}$
every cluster has fewer than $\kappa n$ tiles.
\end{lemma}

\begin{proof}
Let $m=\lceil\kappa n\rceil$. If a cluster with at least $\kappa n$ tiles
exists, then some connected set of $m$ tiles consists of bad tiles. There are
$2d^n$ tiles, so the probability of this is at most
$2d^n(e\Delta)^mr^m\le2\big(d(e\Delta r)^\kappa\big)^n\le2^{1-n}$.
\end{proof}

For a disk $B$ in a coordinate $\zeta$ and $m\ge1$, let $T_m(B)$ be the total
area of the $n$-tiles $Y\subset B$ that belong to a connected set of $m$ tiles
all of which are bad. If a cluster has at least $m$ tiles, then each of its
tiles belongs to such a set.

\begin{lemma}[Area of large clusters]\autolabel{L:area}
Let $G(m):=m\Delta^mC_0^{4m+2}$. There are constants $C_3$ and $n_1$, depending
only on $f$ and $\mathcal C$, such that for $n\ge n_1$, $a\ge1$ and every disk
$B=B(x,R)$ with $|\zeta(x)|\le\frac74$ and $R\le\frac1{10}$, the
inequalities
\begin{equation}\label{eq:Tm}
T_m(B)\le G(m)\Big(4e\,(e\Delta r)^m\area(B^+)
+4\pi a\,n\,C^2\theta^{2n}\Big),\qquad 1\le m\le n,
\end{equation}
hold simultaneously with probability at least $1-C_3n^2\,2^{-an}$. Here
$B^+:=B(x,R+nC\theta^n)$.
\end{lemma}

\begin{proof}
We choose $n_1$ so large that for $n\ge n_1$ every $n$-tile that can be reached
from a tile meeting $B^+$ in at most $2n$ steps between adjacent tiles is
contained in $\{|\zeta|\le2\}$. This is possible, because $|\zeta|\le1.85$ on $B$
and $n\theta^n\to0$. So (G2)--(G5) apply to all tiles below.
Fix $m\le n$. Let $\mathfrak U$ be the set of all connected sets of $m$ tiles
that are contained in $B^+$. Choose a maximal family $U_1,\dots,U_q$ of
pairwise disjoint members of $\mathfrak U$ consisting of bad tiles. Let $Y$ be
a tile that is counted in $T_m(B)$. By (G2), the corresponding set of $m$ bad
tiles belongs to $\mathfrak U$. By maximality it has a tile in common with some
$U_i$. So $Y$ can be reached from $U_i$ in at most $m$ steps between adjacent
tiles. There are at most $m\Delta^m$ such tiles $Y$ for a given $i$, and each is joined
to the tile of least area in $U_i$ by a chain of at most $2m$ steps. By (G3) and
(G4), $\area Y\le C_0^{4m+2}a(U_i)$, where $a(U)$ is the least area of a tile
of $U$. Hence
\[
T_m(B)\le G(m)\sum_{i=1}^qa(U_i).
\]

We say that $U\in\mathfrak U$ is in class $l\in\Z$ if
$2^{-l-1}<a(U)\le2^{-l}$. By (G2) and (G3) at most $C_3n$ classes are
non-empty. Let $\tau_l$ be the number of tiles in $B^+$ with area in
$(2^{-l-1},2^{-l}]$. Assigning to each $U$ a tile of least area, we see that
there are at most $\tau_l(e\Delta)^m$ sets in class $l$. The expected number of
sets of class $l$ consisting of bad tiles is therefore at most
$q_l:=\tau_l(e\Delta r)^m$. Events for disjoint sets of tiles are independent.
So the probability that there are $\nu$ pairwise disjoint sets of class $l$
consisting of bad tiles is at most $q_l^\nu/\nu!\le(eq_l/\nu)^\nu$. Let
$\nu_l:=\max\{2eq_l,an\}$. With $\nu=\lceil\nu_l\rceil$ this probability is at
most $2^{-an}$. Outside of an event of probability at most $C_3n2^{-an}$, at
most $\nu_l$ of the sets $U_i$ are in class $l$, for every $l$, and then
\[
\sum_ia(U_i)\le\sum_{l:\,\tau_l>0}2^{-l}\nu_l
\le2e(e\Delta r)^m\sum_l2^{-l}\tau_l+an\sum_{l:\,\tau_l>0}2^{-l}.
\]
Here $\sum_l2^{-l}\tau_l\le2\area(B^+)$, because tiles have disjoint
interiors, and
$\sum_{l:\tau_l>0}2^{-l}\le4\max_X\area X\le4\pi C^2\theta^{2n}$. A
union bound over $m\le n$ finishes the proof.
\end{proof}

\subsection{Modulus and bad tiles}

Let $\zeta$ be one of the two coordinates and let $\Gamma$ be a family of curves
in $\{|\zeta|\le2\}$. Let $\Gamma_0$ be the set of those $\gamma\in\Gamma$ that
are not rectifiable or meet the null set $Z$ of \eqref{eq:null} in a set of
positive length. Then $M(\Gamma_0)=0$ by (Q4), and $M(h_n\Gamma_0)=0$ by (Q3).

\begin{lemma}[Pull-back on good tiles]\autolabel{L:pullback}
Let $\varrho_1\ge0$ be a Borel function with
$\int_{\gamma\setminus E}\varrho_1\,|dw|\ge1$ for all
$\gamma\in\Gamma\setminus\Gamma_0$. Then
$M(h_n\Gamma)\le K_1\int\varrho_1^2\,dA_{\rm euc}$.
\end{lemma}

\begin{proof}
Let $\ell:=|\dee h_n|-|\deebar h_n|$, which is positive almost everywhere. Put
$\varrho':=(\varrho_1/\ell)\circ h_n^{-1}$ on $h_n(\hC\setminus E)$ and
$\varrho':=0$ on $h_n(E)$. By (Q1), (Q3) and (Q4) there is a family
$\Gamma_1\supset\Gamma_0$ with $M(h_n\Gamma_1)=0$ such that for all
$\gamma\in\Gamma\setminus\Gamma_1$ the map $h_n$ is absolutely continuous on
$\gamma$ and differentiable with $\ell>0$ at almost every point of $\gamma$, and
hence
\[
\int_{h_n\circ\gamma}\varrho'\,|dw|\ge\int_{\gamma\setminus E}\varrho_1\,|dw|\ge1 .
\]
So $M(h_n\Gamma)\le M(h_n(\Gamma\setminus\Gamma_1))\le\int\varrho'^2$. On good tiles the dilatation of $h_n$ is at
most $k_1$, so
\[
\int\varrho'^2=\int_{\hC\setminus E}\varrho_1^2\,\frac{J_{h_n}}{\ell^2}
=\int_{\hC\setminus E}\varrho_1^2\,
\frac{|\dee h_n|+|\deebar h_n|}{|\dee h_n|-|\deebar h_n|}
\le K_1\int\varrho_1^2 .\qedhere
\]
\end{proof}

\subsection{Rerouting around bad clusters}

The proof of Proposition~\ref{P:annuli} has a deterministic part,
Lemma~\ref{L:reroute}, and a probabilistic part, Lemma~\ref{L:good}. Let
\[
F(m):=4\Delta C_0^6\,m^3C_0^{4m}\quad(m\ge1),\qquad F(0):=0 .
\]

\begin{lemma}[Rerouting]\autolabel{L:reroute}
Fix a sample of the coefficients $\mu_X$ of level $n$. Let $\zeta$ be one of the
two coordinates, let $|\zeta(x)|\le\frac32$ and $0<\rho\le r_0$, and put
$\mathcal A:=A(x,\rho,2\rho)$. Let $\mathfrak K$ be the set of clusters that meet
$\mathcal A$. Suppose that every $\cK\in\mathfrak K$ is visible in $\zeta$ and
satisfies $\diam N(\cK)<\rho$. Then
\[
M\big(\Gamma_{\rm join}(h_n(\mathcal A))\big)\le
K_1\Big(6\pi+\frac{2\Delta}{\rho^2}\sum_{\cK\in\mathfrak K}F(|\cK|)\,a(\cK)\Big).
\]
\end{lemma}

\begin{proof}
Let $\Gamma:=\Gamma_{\rm join}(\mathcal A)$. Since $h_n$ is a homeomorphism,
$h_n\Gamma=\Gamma_{\rm join}(h_n(\mathcal A))$. Define
\[
\varrho_1:=\frac1\rho\one_{\mathcal A\setminus E}
+\sum_{\cK\in\mathfrak K}\frac{2C_0\diam\cK}{s_\cK\,\rho}\,\one_{\Col(\cK)} .
\]

\emph{Step 1: $\int_{\gamma\setminus E}\varrho_1\,|dw|\ge1$ for all
$\gamma\in\Gamma\setminus\Gamma_0$.} Let $\mathfrak K_\gamma\subset\mathfrak K$ be the
set of clusters that meet $\gamma((0,1))$. The map $w\mapsto|w-x|$ is
$1$-Lipschitz, and the image of $\gamma((0,1))$ contains $(\rho,2\rho)$. It maps
$\gamma((0,1))\cap E$ into a set of measure at most
$\sum_{\mathfrak K_\gamma}\diam\cK$. So the length of $\gamma\setminus E$ is at
least $\rho-\sum_{\mathfrak K_\gamma}\diam\cK$, and
\begin{equation}\label{eq:adm1}
\int_{\gamma\setminus E}\frac1\rho\one_{\mathcal A\setminus E}\,|dw|
\ge1-\frac1\rho\sum_{\mathfrak K_\gamma}\diam\cK .
\end{equation}

Let $\cK\in\mathfrak K_\gamma$ and choose $t_0\in(0,1)$ with
$\gamma(t_0)\in\cK$. Since $\diam N(\cK)<\rho\le\diam\gamma$, the curve $\gamma$
is not contained in $N(\cK)$. Reversing the orientation of $\gamma$ if necessary,
we may assume that it leaves $\inte N(\cK)$ after the time $t_0$. Let $t_2$ be
the first time after $t_0$ with $\gamma(t_2)\notin\inte N(\cK)$, and let $t_1$ be
the last time in $[t_0,t_2]$ with $\gamma(t_1)\in\cK$. Then
$\gamma(t_2)\in\dee N(\cK)$, and
$\gamma((t_1,t_2))\subset\inte N(\cK)\setminus\cK$. By \eqref{eq:collar} the arc
$\gamma|_{[t_1,t_2]}$ has length at least $s_\cK/C_0$. Since
$\gamma\notin\Gamma_0$, almost every point of this arc (with respect to length)
is an interior point of an $n$-tile. This tile is contained in $N(\cK)$ and is not in
$\cK$, so it belongs to $\Col(\cK)$ and is good. Therefore
\begin{equation}\label{eq:adm2}
\int_{\gamma\setminus E}\frac{2C_0\diam\cK}{s_\cK\,\rho}\,\one_{\Col(\cK)}\,|dw|
\ge\frac{2\diam\cK}\rho .
\end{equation}
Adding \eqref{eq:adm1} and the inequalities \eqref{eq:adm2} for all
$\cK\in\mathfrak K_\gamma$ we obtain
\[
\int_{\gamma\setminus E}\varrho_1\,|dw|
\ge1+\frac1\rho\sum_{\mathfrak K_\gamma}\diam\cK\ge1 .
\]
The collars of different clusters may overlap. This does not matter, since
$\varrho_1$ is defined as a sum.

\emph{Step 2: the area.} An interior point of an $n$-tile $T$ lies in $\Col(\cK)$
only if $T$ is adjacent to a tile of $\cK$. Different clusters have no tiles in
common, so by (G1) almost every point lies in at most $\Delta$ collars. By the
Cauchy--Schwarz inequality,
\[
\int\varrho_1^2\,dA_{\rm euc}\le\frac2{\rho^2}\area\mathcal A
+2\Delta\sum_{\cK\in\mathfrak K}
\Big(\frac{2C_0\diam\cK}{s_\cK\,\rho}\Big)^2\area\Col(\cK).
\]
The first term is $6\pi$. By \eqref{eq:cl1} and \eqref{eq:cl2},
\begin{align*}
\Big(\frac{2C_0\diam\cK}{s_\cK\,\rho}\Big)^2\area\Col(\cK)
&\le\frac{4C_0^2|\cK|^2C_0^{2|\cK|}}{\rho^2}\cdot
\pi\Delta|\cK|\,C_0^{2|\cK|+2}\cdot\frac{C_0^2\,a(\cK)}\pi\\
&=\frac{F(|\cK|)\,a(\cK)}{\rho^2}.
\end{align*}
The claim follows from Lemma~\ref{L:pullback}.
\end{proof}

\begin{lemma}[Good event]\autolabel{L:good}
One can choose $k_1\in(0,1)$ and $\theta_*\in(\theta,1)$, depending only on $f$,
$\mathcal C$, $\lambda_b$ and $\lambda_w$, such that with $\eps_n:=\theta_*^n$
the following holds. There are events $\Omega_n$ with $\PP(\Omega_n)\to1$ and an
integer $n_2$ such that for $n\ge n_2$, on $\Omega_n$, for each of the two
coordinates $\zeta$, all $x$ with $|\zeta(x)|\le\frac32$ and all
$\rho\in[\eps_n,r_0]$, every cluster $\cK$ that meets $A(x,\rho,2\rho)$ is visible
in $\zeta$ and satisfies $\diam N(\cK)<\rho$, and
\[
\sum_{\cK\cap A(x,\rho,2\rho)\neq\emptyset}F(|\cK|)\,a(\cK)\le(81\pi+1)\rho^2 .
\]
\end{lemma}

\begin{proof}
\emph{Choice of constants.} Let $G(m)$ be as in Lemma~\ref{L:area} and let
$C_1$ be such that $F(m)G(m)\le e^{C_1m}$ for all $m\ge1$. We choose, in this
order: $\theta_*\in(\theta,1)$; $\kappa\in(0,1]$ with
$\theta^2e^{C_1\kappa}<\theta_*^2$; $r_1>0$ with $e\Delta r_1<1$,
\begin{equation}\label{eq:r1}
(e\Delta r_1)^\kappa d\le\tfrac12\quad\text{and}\quad
4e\sum_{m\ge1}F(m)G(m)(e\Delta r_1)^m\le1 ;
\end{equation}
and $k_1<1$ with $r(k_1)\le r_1$. The series converges for small $r_1$, since
$F(m)G(m)\le e^{C_1m}$.

\emph{The event.} For each of the two coordinates let $\mathcal N_n$ be the set of
disks whose centres are the points of a square grid of mesh $\eps_n/4$ in
$\{|\zeta|\le\frac74\}$ and whose radii are the numbers
$8r_0\,2^{-i}\ge4\eps_n$, $i\ge0$. There is a constant $C_2$ with
$\#\mathcal N_n\le e^{C_2n}$. Fix $a\ge1$ with $e^{C_2}2^{-a}<1$. Let $\Omega_n$ be
the event that the conclusion of Lemma~\ref{L:clusters} holds and that the
inequalities \eqref{eq:Tm} hold for all $B\in\mathcal N_n$ in both coordinates.
Lemma~\ref{L:area} applies to these disks, because $8r_0<\frac1{10}$. Hence
\[
1-\PP(\Omega_n)\le2^{1-n}+2e^{C_2n}\cdot C_3n^2\,2^{-an}\longrightarrow0 .
\]

\emph{Clusters are visible and small.} Let $n$ be so large that every $n$-tile
that meets $\{|\zeta|\le\frac{15}8\}$ is contained in $\{|\zeta|\le2\}$, and that
$(\kappa n+3)C\theta^n<\eps_n/10$. Assume that $\Omega_n$ occurs and let $\cK$ be
a cluster that meets $A(x,\rho,2\rho)$. Every $n$-tile meeting $N(\cK)$ can be
reached from a tile of $\cK$ that meets $A(x,\rho,2\rho)$ by a chain of at most
$\kappa n+3$ tiles, including the first one. Now
$|\zeta|\le\frac32+2r_0$ on $A(x,\rho,2\rho)$. By induction along the chain and (G2),
all its tiles lie in $\{|\zeta|\le\frac{15}8\}$ and have diameter at most
$C\theta^n$. So $\cK$ is visible, and
$\diam N(\cK)\le(\kappa n+2)C\theta^n<\eps_n/10<\rho$.

\emph{The sum.} By the last estimate, all clusters that meet $A(x,\rho,2\rho)$ lie
in $B(x,3\rho)$. There is a disk $B\in\mathcal N_n$ with radius in
$[4\rho,8\rho]$ whose centre has distance at most $\eps_n\le\rho$ from $x$, and
then $B(x,3\rho)\subset B$. Write
$F(|\cK|)=\sum_{m\le|\cK|}(F(m)-F(m-1))$ and note that $F$ is increasing. If
$|\cK|\ge m$, then all tiles of $\cK$ are counted in $T_m(B)$, and $a(\cK)$ is at
most the area of any of them. Since $|\cK|<\kappa n$ for all clusters,
\[
\sum_{\cK}F(|\cK|)\,a(\cK)
\le\sum_{m<\kappa n}F(m)\sum_{|\cK|\ge m}a(\cK)
\le\sum_{m<\kappa n}F(m)\,T_m(B),
\]
where $\cK$ runs through the clusters that meet $A(x,\rho,2\rho)$. The disk $B^+$
in \eqref{eq:Tm} has radius at most $9\rho$ for large $n$. By \eqref{eq:Tm} and
\eqref{eq:r1} the right-hand side is at most
\[
\area(B^+)+4\pi a\,C^2\,n^2e^{C_1\kappa n}\theta^{2n}
\le81\pi\rho^2+\eps_n^2\le(81\pi+1)\rho^2
\]
for large $n$, because $\theta^2e^{C_1\kappa}<\theta_*^2$. All conditions
on $n$ are uniform in $x$ and $\rho$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{P:annuli}]
Let $k_1$, $\eps_n$ and $\Omega_n$ be as in Lemma~\ref{L:good}, and let
$n\ge n_2$. On $\Omega_n$, Lemmas~\ref{L:reroute} and \ref{L:good} give
\[
M\big(\Gamma_{\rm join}(h_n(A(x,\rho,2\rho)))\big)\le K_1C_*,\qquad
C_*:=6\pi+2\Delta(81\pi+1),
\]
for each coordinate $\zeta$, all $x$ with $|\zeta(x)|\le\frac32$ and all
$\rho\in[\eps_n,r_0]$. By the definition of $\Mod$ as a reciprocal this means that
$\Mod h_n(A(x,\rho,2\rho))\ge c_0:=(K_1C_*)^{-1}$. So $h_n\in\cR(c_0,\eps_n)$ on
$\Omega_n$, and $\PP(\Omega_n)\to1$.
\end{proof}

\section{Compactness and the family of limits}\label{S:limits}

\begin{lemma}\autolabel{L:cpt}
Let $c>0$.
\begin{itemize}
\item[(i)] There is an increasing function $\omega_c$ with
$\omega_c(t)\to0$ as $t\to0$ such that
\[
\sigma(\psi(x),\psi(y))\le\omega_c\big(\max\{\sigma(x,y),\eps\}\big)
\]
for all $0<\eps\le r_0$, $\psi\in\cR(c,\eps)$ and $x,y\in\hC$.
\item[(ii)] Let $\psi_n\in\cR(c,\eps_n)$ be \emph{orientation-preserving}, let
$\eps_n\to0$, and suppose that $\psi_n\to H$ uniformly. Then $H$ is an
$L$-quasiconformal homeomorphism that fixes $0,1,\infty$, where $L$ depends only
on $c$.
\end{itemize}
\end{lemma}

\begin{proof}
Let $x\in\hC$, and choose a coordinate $\zeta$ with $|\zeta(x)|\le\frac32$. A
Euclidean disk of radius $2r_0$ about $x$ contains at most one of the points
$0,1,\infty$. The distances between these points in the metric $\sigma$ are at
least $\sqrt2$.

(i) Let $y$ be a point with $|\zeta(x)-\zeta(y)|\le t$, where
$\eps\le t\le r_0$, and let $N$ be the largest integer with $2^Nt\le2r_0$. The
ring $\psi(A(x,t,2^Nt))$ contains the disjoint rings
$\psi(A(x,2^it,2^{i+1}t))$, $0\le i<N$, so its modulus is at least $Nc$. It
separates $\{\psi(x),\psi(y)\}$ from two of the points $0,1,\infty$. By
Lemma~\ref{L:ring}(i),
\[
\min\big\{\sigma(\psi(x),\psi(y)),\sqrt2\big\}\le\Big(\frac{4\pi}{Nc}\Big)^{1/2}.
\]
The right-hand side tends to $0$ as $t\to0$. This gives (i), since $\sigma$ and the
Euclidean metric are comparable for $|\zeta|\le2$.

(ii) Let $\rho\in[\eps_n,r_0]$, and let $u$, $w$ be points with
$|u-x|\le\rho$ and $|w-x|\ge2\rho$ (in the coordinate $\zeta$; $w$ may be any
point outside $B(x,2\rho)$). At least two of the points $0,1,\infty$ are
outside $B(x,2\rho)$, and one of them, $b'$, satisfies
$\sigma(\psi_n(x),b')\ge\frac1{\sqrt2}$. The ring $\psi_n(A(x,\rho,2\rho))$ separates
$\{\psi_n(x),\psi_n(u)\}$ from $\{\psi_n(w),b'\}$. By Lemma~\ref{L:ring}(ii),
$\sigma(\psi_n(x),\psi_n(w))\ge\lambda\,\sigma(\psi_n(x),\psi_n(u))$ with
$\lambda=\lambda(c)$. Letting $n\to\infty$ we obtain
\begin{equation}\label{eq:weakqs}
\sigma(H(x),H(u))\le\lambda^{-1}\sigma(H(x),H(w))
\end{equation}
whenever $0<\rho\le r_0$, $|u-x|\le\rho$ and $|w-x|\ge2\rho$.

\emph{Injectivity.} Suppose $H(x)=H(w)$ with $w\ne x$. By \eqref{eq:weakqs}
with small $\rho$, $H$ is constant in a neighbourhood of $x$. The same applies
to every point of the level set $H^{-1}(H(x))$, since this set has more than
one point. So the level set is open and closed, and $H$ is constant. But
$H(0)=0\ne1=H(1)$. Hence $H$ is injective, and a continuous injective map
$\hC\to\hC$ is a homeomorphism. As a uniform limit of orientation-preserving
homeomorphisms, it preserves orientation.

\emph{Quasiconformality.} We may choose the coordinate $\zeta$ so that
$|\zeta(x)|\le1$. For $|\zeta(y)|\le\frac{3}{2}$ and small $s$ let
$D(y,s)$ be the $\sigma$-diameter of $H(\overline B(y,s))$. By
\eqref{eq:weakqs},
\begin{equation}\label{eq:Dys}
D(y,s)\le2\lambda^{-1}\sigma(H(y),H(w))\quad\text{if }|w-y|=2s .
\end{equation}
Let $|y-x|=s$ and apply \eqref{eq:Dys} with $w=2x-y$. Since
$y,w\in\overline B(x,s)$, we get $D(y,s)\le2\lambda^{-1}D(x,s)$. Now let
$|u-x|=2s$ and let $y$ be the midpoint of $x$ and $u$. Then
$x,u\in\overline B(y,s)$, and for all $w$ with $|w-x|=2s$,
\[
\sigma(H(x),H(u))\le D(y,s)\le2\lambda^{-1}D(x,s)
\le4\lambda^{-2}\sigma(H(x),H(w)).
\]
So the linear dilatation of $H$ is at most $4\lambda^{-2}$ at every point of
$\hC$. By the metric definition of quasiconformality
(\cite[Ch.~IV]{LV}, \cite[\S34]{Va}), an orientation-preserving homeomorphism
with this property is $L$-quasiconformal with $L=L(\lambda)$.
\end{proof}

For $c_0$ as in Proposition~\ref{P:annuli}, let $L$ be the corresponding
constant of Lemma~\ref{L:cpt}(ii).

\begin{definition}[Limit family]\autolabel{D:family}
A \emph{limit family} is a sequence $(H_i)_{i\ge0}$ of random elements of the space
$C(\hC,\hC)$ of continuous maps for which there are integers $n_k\to\infty$ such
that, for every $i\ge0$, $h_{n_k-i}\to H_i$ in law as $k\to\infty$, with respect to
uniform convergence on $\hC$.
\end{definition}

The maps $H_i$ with different $i$ need not be defined on the same probability space.
Only their individual laws matter, in accordance with Remark~\ref{R:levels}.

\begin{proposition}[Limit families]\autolabel{L:family}
Every sequence of integers tending to $\infty$ has a subsequence $(n_k)$ that
defines a limit family. If $(H_i)_{i\ge0}$ is a limit family, then each $H_i$ is
almost surely an $L$-quasi\-conformal homeomorphism fixing $0,1,\infty$, and the
following holds.
\begin{itemize}
\item[(T)] Let $V\subset\C\setminus P$ be a simply connected domain, let $g$ be a
branch of $f^{-j}$ on $V$, $j\ge0$, and let $Q\subset V$ be a quadrilateral.
Then $R_{H_i}(g(Q))$ and $R_{H_{i+j}}(Q)$ have the same law, for every
$i\ge0$.
\item[(I)] If $Q_1,\dots,Q_N$ are pairwise disjoint quadrilaterals, then
the random variables $R_{H_i}(Q_1)$, \dots, $R_{H_i}(Q_N)$ are independent, for
every $i\ge0$.
\end{itemize}
\end{proposition}

\begin{proof}
By Proposition~\ref{P:annuli} and Lemma~\ref{L:cpt}(i),
\[
\PP\Big(\sup_{\sigma(x,y)\le\delta}\sigma(h_n(x),h_n(y))
\le\omega_{c_0}(\max\{\delta,\eps_n\})\ \text{for all }\delta>0\Big)\to1 .
\]
By the Arzel\`a--Ascoli theorem the laws of the $h_n$ form a tight sequence of
probability measures on the complete separable metric space $C(\hC,\hC)$; compare
\cite[Ch.~2]{Bil}. By Prokhorov's
theorem and a diagonal argument there is a subsequence along which all
sequences $h_{n_k-i}$, $i\ge0$, converge in law.

Now let $(H_i)_{i\ge0}$ be a limit family defined by $(n_k)$. Fix $i$ and write
$n_k'=n_k-i$. By Skorokhod's representation theorem
\cite[Ch.~1]{Bil} we may assume that $h_{n_k'}\to H_i$ uniformly, almost
surely. The probability that $h_{n_k'}\in\cR(c_0,\eps_{n_k'})$ for infinitely
many $k$ is at least
$\limsup_k\PP(h_{n_k'}\in\cR(c_0,\eps_{n_k'}))=1$. On this event
Lemma~\ref{L:cpt}(ii) shows that $H_i$ is an $L$-quasiconformal
homeomorphism, since quasiconformal maps preserve orientation.

By Lemma~\ref{L:crit}(i), the vectors $(R_{n_k'}(Q_l))_l$ converge almost
surely, and hence in law, to $(R_{H_i}(Q_l))_l$. This holds for every $i\ge0$.
By Lemma~\ref{L:transfer}, applied with $n=n_k-i$ and $n-j=n_k-(i+j)$, the
variables $R_{n_k-i}(g(Q))$ and $R_{n_k-(i+j)}(Q)$ have the same law for large
$k$. Their limits in law are $R_{H_i}(g(Q))$ and $R_{H_{i+j}}(Q)$, which proves
(T). Finally, (I) follows from Lemma~\ref{L:indep}, because independence is
preserved by convergence in law.
\end{proof}

Let $\cS$ be the set of marked squares contained in $\C\setminus P$. For a limit
family $(H_i)_{i\ge0}$ put
\begin{equation}\label{eq:Kstar}
K^*:=\sup_{i\ge0}\ \sup_{S\in\cS}\ \esssup R_{H_i}(S) .
\end{equation}
Then $1\le K^*\le L$: the lower bound follows from \eqref{eq:dual}, and the
upper bound follows from Lemma~\ref{L:ratio}(ii).

\begin{corollary}\autolabel{C:Kstar}
Let $(H_i)_{i\ge0}$ be a limit family. Then each $H_i$ is almost surely
$K^*$-quasiconformal. If $K^*=1$ for every limit family, then $h_n\to\id$
uniformly in probability.
\end{corollary}

\begin{proof}
Let $\cS_0$ be a countable dense subset of $\cS$. Almost surely
$R_{H_i}(S)\le K^*$ for all $S\in\cS_0$. The first claim follows from
Lemma~\ref{L:crit}(ii). If $K^*=1$, the same lemma gives $H_0=\id$ almost
surely. By Proposition~\ref{L:family}, every subsequence of $(h_n)$ has a further subsequence that
converges in law to the constant $\id$. Convergence in law to a constant is
convergence in probability.
\end{proof}

\section{Improvement of the distortion of a square}\label{S:improve}

The main result of this section, Lemma~\ref{L:ED2p}, is a variant of
\cite[Lemma~6.5]{IM23}, in which the small squares are replaced by conformal
images of squares. It says that a quasiconformal map can stretch a square by the
maximal factor only if it stretches most of the small squares with nearly the same
direction as well. We first prove two auxiliary statements.

\begin{lemma}[Length--area estimate]\autolabel{L:lengtharea}
Let $Q$ be a marked square with direction $\beta$, and let $\chi$ be a
quasiconformal map from a neighbourhood of $Q$ into $\C$ with dilatation $\nu$. Then
\begin{equation}\label{eq:lengtharea}
\Mod\chi(Q)\le\frac1{\area Q}\int_Q
\frac{|1+\nu e^{-2i\beta}|^2}{1-|\nu|^2}\,dA_{\rm euc} .
\end{equation}
\end{lemma}

\begin{proof}
Let $q$ be the side length of $Q$ and let $\dee_\beta$ be the derivative in the
direction $e^{i\beta}$. Let $\varrho$ be admissible for the family
$\Gamma_{\chi(Q)}$. The map $\chi$ has weak derivatives in $L^2_{\rm loc}$, so it
is absolutely continuous on almost every segment $I\subset Q$ with direction
$\beta$ that joins the sides of $Q$. For almost every such $I$ the curve $\chi(I)$ is
rectifiable and belongs to $\Gamma_{\chi(Q)}$, and hence
$\int_I(\varrho\circ\chi)|\dee_\beta\chi|\,|dw|\ge1$. We integrate over the
segments, which fill $Q$, and use the Cauchy--Schwarz inequality:
\begin{align*}
q&\le\int_Q(\varrho\circ\chi)\,|\dee_\beta\chi|\,dA_{\rm euc}\\
&\le\Big(\int_Q(\varrho\circ\chi)^2J_\chi\,dA_{\rm euc}\Big)^{1/2}
\Big(\int_Q\frac{|\dee_\beta\chi|^2}{J_\chi}\,dA_{\rm euc}\Big)^{1/2}.
\end{align*}
By (Q1) and the change of variables formula the first integral on the right is at
most $\int\varrho^2\,dA_{\rm euc}$. Taking the infimum over $\varrho$ we get
\[
\Mod\chi(Q)=\frac1{M(\Gamma_{\chi(Q)})}
\le\frac1{q^2}\int_Q\frac{|\dee_\beta\chi|^2}{J_\chi}\,dA_{\rm euc}.
\]
Now \eqref{eq:lengtharea} follows from
$\dee_\beta\chi=e^{i\beta}\dee\chi+e^{-i\beta}\deebar\chi
=e^{i\beta}\dee\chi\,(1+\nu e^{-2i\beta})$ and
$J_\chi=|\dee\chi|^2(1-|\nu|^2)$.
\end{proof}

For $|\nu|<1$ and $\phi\in\R/\pi\Z$ put
\[
D_+(\nu):=\frac{|1+\nu|^2}{1-|\nu|^2},\qquad
D_-(\nu,\phi):=\frac{|1-\nu e^{-2i\phi}|^2}{1-|\nu|^2}.
\]

\begin{lemma}[Pointwise gap]\autolabel{L:gap}
Let $K>1$ and $k=(K-1)/(K+1)$, and let $\phi_0\in(0,\frac\pi4)$ be given by
$\cos2\phi_0=\frac{1+k}2$. Then $D_+(\nu)\le K$ and $D_-(\nu,\phi)\le K$ for
$|\nu|\le k$. There are $\delta,\eta\in(0,1)$, depending only on $K$, such that
for $|\nu|\le k$ and $\phi\in[-\phi_0,\phi_0]$ modulo $\pi$
\begin{equation}\label{eq:gap}
D_-(\nu,\phi)\le1-\eta\ \text{ if }|\nu-k|<\delta,\qquad
D_+(\nu)\le K-\eta\ \text{ if }|\nu-k|\ge\delta .
\end{equation}
\end{lemma}

\begin{proof}
Both $D_+$ and $D_-$ are at most $(1+|\nu|)/(1-|\nu|)\le(1+k)/(1-k)=K$, and
$D_+(\nu)=K$ only if $|\nu|=k$ and $|1+\nu|=1+|\nu|$, that is, only for $\nu=k$. For
$|\phi|\le\phi_0$ we have $\cos2\phi\ge\frac{1+k}2$, and hence
\[
D_-(k,\phi)=\frac{1-2k\cos2\phi+k^2}{1-k^2}
\le\frac{1-k(1+k)+k^2}{1-k^2}=\frac1{1+k}<1 .
\]
The function $D_-$ is uniformly continuous on
$\{|\nu|\le k\}\times[-\phi_0,\phi_0]$. So there is $\delta\in(0,1)$ with
$D_-(\nu,\phi)\le\frac12\big(1+\frac1{1+k}\big)$ for $|\nu-k|<\delta$. The
continuous function $D_+$ is smaller than $K$ on the compact set
$\{|\nu|\le k,\ |\nu-k|\ge\delta\}$. Hence \eqref{eq:gap} holds if $\eta$ is small
enough.
\end{proof}

\begin{lemma}[Packing lemma]\autolabel{L:ED2p}
Let $K>1$, and let $\phi_0=\phi_0(K)$ be as in Lemma~\ref{L:gap}. There is
$\eps_1=\eps_1(K)>0$ with the following property. Let $S$ be a marked square with direction $\theta$, and let
$\Phi\co S\to\C$ be the restriction of a $K$-quasiconformal map defined in a
neighbourhood of $S$. For $l=1,\dots,N$, $N\ge0$, let $Q_l$ be a marked square with
direction $\beta_l$, and let $g_l$ be a conformal map defined in a
neighbourhood of $Q_l$. Suppose that the sets $T_l:=g_l(Q_l)$ are pairwise disjoint subsets of
$S$, and that for all $l$
\begin{itemize}
\item[(a)] $\arg g_l'(w)+\beta_l-\theta\in[-\phi_0,\phi_0]$ modulo $\pi$ for
all $w\in Q_l$;
\item[(b)] $\max_{Q_l}|g_l'|^2\le2\min_{Q_l}|g_l'|^2$;
\item[(c)] $R_\Phi(T_l)\le1$.
\end{itemize}
Then
\[
R_\Phi(S)\le K-\eps_1\,\frac{\sum_l\area T_l}{\area S}.
\]
\end{lemma}

\begin{proof}
Let $k=(K-1)/(K+1)$, let $\delta,\eta$ be as in Lemma~\ref{L:gap}, and put
\[
p_0:=\frac\eta{K-1+\eta},\qquad\eps_1:=\frac{\eta p_0}2 .
\]
Let $\mu$ be the dilatation of $\Phi$ and put $\tilde\mu:=\mu e^{-2i\theta}$, so that
$|\tilde\mu|\le k$ almost everywhere.

\emph{Step 1: the square $S$.} Since $\Mod S=1$, Lemma~\ref{L:lengtharea} gives
\begin{equation}\label{eq:S}
R_\Phi(S)=\Mod\Phi(S)\le\frac1{\area S}\int_SD_+(\tilde\mu)\,dA_{\rm euc} .
\end{equation}

\emph{Step 2: one small quadrilateral.} Fix $l$ and drop the index. We claim that
\begin{equation}\label{eq:step2}
\area\big\{z\in T:\ D_+(\tilde\mu(z))\le K-\eta\big\}\ge\frac{p_0}2\area T .
\end{equation}
By \eqref{eq:confinv} the dilatation $\nu$ of $\Phi\circ g$ satisfies
\begin{equation}\label{eq:nu}
\nu(w)e^{-2i\beta}=\mu(g(w))e^{-2i(\arg g'(w)+\beta)}
=\tilde\mu(g(w))e^{-2i\phi(w)},
\end{equation}
where $\phi(w):=\arg g'(w)+\beta-\theta$. As $g$ is conformal,
$\Mod T=\Mod Q=1$. By (c), $\Mod(\Phi\circ g)(Q)=R_\Phi(T)\le1$, and therefore
$\Mod(\Phi\circ g)(Q^\circ)\ge1$ by \eqref{eq:dual}. The marked square $Q^\circ$ has
direction $\beta+\frac\pi2$, and $e^{-2i(\beta+\pi/2)}=-e^{-2i\beta}$. So
Lemma~\ref{L:lengtharea}, applied to $\chi=\Phi\circ g$ and $Q^\circ$, and
\eqref{eq:nu} give
\[
1\le\frac1{\area Q}\int_QD_-\big(\tilde\mu(g(w)),\phi(w)\big)\,dA_{\rm euc}(w).
\]
Let $Q':=\{w\in Q:|\tilde\mu(g(w))-k|\ge\delta\}$ and
$p:=\area Q'/\area Q$. By (a) and Lemma~\ref{L:gap} the integrand is at most
$1-\eta$ on $Q\setminus Q'$ and at most $K$ on $Q'$. Hence
$1\le(1-p)(1-\eta)+pK$, which means that $p\ge p_0$. By (b),
\begin{align*}
\area g(Q')&=\int_{Q'}|g'|^2\,dA_{\rm euc}\ge p\,\area Q\cdot\min_Q|g'|^2\\
&\ge\frac p2\,\area Q\cdot\max_Q|g'|^2\ge\frac{p_0}2\area T .
\end{align*}
On $g(Q')$ we have $|\tilde\mu-k|\ge\delta$, and hence
$D_+(\tilde\mu)\le K-\eta$ by \eqref{eq:gap}. This proves \eqref{eq:step2}.

\emph{Step 3: conclusion.} The sets $T_l$ are pairwise disjoint subsets of $S$. By
\eqref{eq:step2}, $D_+(\tilde\mu)\le K-\eta$ on a subset of $S$ of area at least
$\frac{p_0}2\sum_l\area T_l$, and $D_+(\tilde\mu)\le K$ almost everywhere on $S$. So
\eqref{eq:S} implies
\[
R_\Phi(S)\le K-\frac{\eta p_0}2\,\frac{\sum_l\area T_l}{\area S}. \qedhere
\]
\end{proof}

\section{Invariant measure and equidistribution of rotations}
\label{S:equid}

In this section we prove Theorem~\ref{T:equid}. We assume only that $f$ is an
expanding rational Thurston map with $\infty\in P$. Recall that $A$ is the
normalized spherical area. A \emph{null set} is a set of area zero. Images and
preimages of null sets under $f$ are null sets. No invariant curve is needed.
Tiles enter this section only through Lemma~\ref{L:pull}, where they may be defined by any
Jordan curve containing $P$: such tiles shrink by \cite[Lemma~6.2]{BM17}.

\subsection{Blowing up}

\begin{lemma}\autolabel{L:blow}
Let $z\in\hC\setminus\bigcup_{n\ge0}f^{-n}(P)$. There are $w_0\in\C$, $s>0$
with $B(w_0,5s)\cap P=\emptyset$, integers $j_r\to\infty$, and branches $g_r$ of
$f^{-j_r}$ on $B(w_0,5s)$ such that, with $W:=B(w_0,s)$,
\[
z\in g_r(W)\quad\text{for all }r,\qquad
\diam g_r(W)\to0\quad\text{as }r\to\infty .
\]
\end{lemma}

\begin{proof}
We first show that there is $s_0>0$, independent of $z$, such that
$\dist_\sigma(f^j(z),P)\ge s_0$ for infinitely many $j$. All cycles of $f$ in
$P$ are repelling, since every cycle of a postcritically finite rational map is
repelling or superattracting \cite[\S14]{Mil}. If $s_0$ is small enough and
$\dist_\sigma(f^j(z),P)<s_0$ for all $j\ge j_0$, then, by continuity, there is
$p\in P$ with $\sigma(f^{j}(z),f^{j-j_0}(p))<s_0$ for all $j\ge j_0$. After
increasing $j_0$ we may assume that $p$ is periodic, of period $l$. By Koenigs'
theorem \cite[\S8]{Mil}, in a suitable coordinate at $p$ the map $f^l$ is
multiplication by a number of modulus greater than $1$. A point whose orbit under $f^l$ stays near $p$ is
therefore equal to $p$. So $f^{j_0}(z)=p$, which is excluded.

The set $\{w:\dist_\sigma(w,P)\ge s_0\}$ is a compact subset of
$\C\setminus P$. We cover it by finitely many disks $B(w_i,s_i)$ with
$B(w_i,5s_i)\cap P=\emptyset$. One of them contains $f^j(z)$ for infinitely many
$j$. This defines $w_0$, $s$ and $j_r$, and $g_r$ is the branch with
$g_r(f^{j_r}(z))=z$. The diameters tend to $0$ by Lemma~\ref{L:pull}(ii).
\end{proof}

By the Koebe distortion theorem \cite[Theorem~1.3]{Pom}, in the situation of Lemma~\ref{L:blow} there
are an absolute constant $C_K$ and radii $t_r\to0$ with
\begin{equation}\label{eq:koebe}
\begin{gathered}
g_r(W)\subset B(z,t_r),\qquad\area g_r(W)\ge C_K^{-1}t_r^2,\\
|g_r'(w)|\le C_K|g_r'(w')|\qquad(w,w'\in W).
\end{gathered}
\end{equation}

Since $J(f)=\hC$, for every disk $W$ there is $i_0$ with
\begin{equation}\label{eq:onto}
f^i(W)=\hC\qquad\text{for all }i\ge i_0
\end{equation}
\cite[\S14]{Mil}.

\begin{lemma}\autolabel{L:spread}
Let $E_0,E_1,E_2,\dots$ be Borel sets with $A(E_0)>0$ and such that
$E_j\setminus f^{-1}(E_{j+1})$ is a null set for all $j\ge0$. Then
$\limsup_{j\to\infty}A(E_j)=1$.
\end{lemma}

\begin{proof}
Let $z\in\C$ be a density point of $E_0$ to which Lemma~\ref{L:blow} applies. By
\eqref{eq:koebe}, the proportion of the area of $g_r(W)$ that is occupied by
$g_r(W)\setminus E_0$ tends to $0$ as $r\to\infty$. Up to a null set,
$W\setminus E_{j_r}\subset f^{j_r}(g_r(W)\setminus E_0)$. The bound on the
distortion in \eqref{eq:koebe} implies $A(W\setminus E_{j_r})\to0$. Let $i_0$
be as in \eqref{eq:onto}. Up to a null set,
\[
\hC\setminus E_{j_r+i_0}\subset f^{i_0}(W\setminus E_{j_r}),
\]
because $f^{i_0}(W\cap E_{j_r})\subset E_{j_r+i_0}$ up to a null set. As
$f^{i_0}$ is Lipschitz, $A(\hC\setminus E_{j_r+i_0})\to0$.
\end{proof}

\subsection{The invariant measure}

The existence and exactness of an absolutely continuous invariant measure for
postcritically finite rational maps with $J(f)=\hC$ are well known; see
\cite{Lyu,Rees,GPS,Bar} and \cite[Theorem~19.2]{BM17}. We include a short proof in our setting, because we
also need that $\mathcal C$ has area zero and because the preceding lemmas give the results
quickly.

In the following proposition the positivity of the density and the uniqueness of
$m$ are part of the conclusion. A Borel set $U$ is a \emph{tail set} if for every $j\ge0$ there is a Borel set
$U_j$ with $U=f^{-j}(U_j)$.

\begin{proposition}\autolabel{P:acim}
\begin{itemize}
\item[(i)] There is a unique $f$-invariant Borel probability measure $m$ that
is absolutely continuous with respect to $A$. Its density is positive almost
everywhere.
\item[(ii)] \textup{(Exactness)} If $U$ is a Borel set such that for every
$j\ge0$ there is a Borel set $U_j$ with $A(U\,\triangle\,f^{-j}(U_j))=0$, then
$A(U)\in\{0,1\}$.
\item[(iii)] Every $f$-invariant Jordan curve has area zero.
\end{itemize}
\end{proposition}

\begin{proof}
(iii) Let $f(\mathcal C)\subset\mathcal C$. If $A(\mathcal C)>0$, then
Lemma~\ref{L:spread} with $E_j=\mathcal C$ for all $j$ gives
$A(\mathcal C)=1$. This is impossible, because the complement of $\mathcal C$
is open and non-empty.

(i) \emph{Existence.} Let $\rho_j$ be the density of $f^j_*A$ with respect to $A$. We
claim that there are $j_1$ and $H\in L^1(A)$ with
\begin{equation}\label{eq:dens}
\rho_j\le H\qquad\text{for all }j\ge j_1 .
\end{equation}
We cover $\hC$ by finitely many sets of the form $U=\{|x|<\frac12\}$, where
$x\co V\to\DD$ is as in Lemma~\ref{L:pull}. It suffices to bound $\rho_j$ on
one of these sets $U$. Put
$r_1:=2^{-1/D}$ and $r_2:=\frac12(1+r_1)$. Let $V'$ be a component of
$f^{-j}(V)$ and let $\zeta$ and $e$ be as in Lemma~\ref{L:pull}(i). Let
$\tau:=\zeta^{-1}\co\DD\to V'$. A point $y\in U$ with $x(y)\ne0$ has $e\le D$
preimages under $f^j$ in $V'$. They are the points $\tau(\zeta)$ with
$\zeta^e=x(y)$. On $U$ the coordinate $x$ is bi-Lipschitz. So the contribution
of such a preimage to $\rho_j(y)$ is at most a constant times
\[
|\tau^\#(\zeta)|^2\,\big|\tfrac{d\zeta}{dx}\big|^2
\le|\tau^\#(\zeta)|^2\,|x(y)|^{\frac2e-2}
\le|\tau^\#(\zeta)|^2\,|x(y)|^{\frac2D-2},
\]
where $\tau^\#$ is the spherical derivative. Here
$|\zeta|=|x(y)|^{1/e}\le r_1$, so the disk $B(\zeta,\frac{1-r_1}2)$ lies in
$\{|\zeta|\le r_2\}$. The image of the latter under $\tau$ lies in
$V'\cap f^{-j}(\{|x|\le r_2\})$, since $|\zeta|^e\le|\zeta|$. By
Lemma~\ref{L:pull}(ii) this image has small diameter if $j\ge j_1$, so that we may
use a Euclidean coordinate on it. The mean value property of
$(\tau')^2$ gives $|\tau^\#(\zeta)|^2\le C'A(V')$ with a constant $C'$ that is
independent of $j$ and $V'$. The sets $V'$ are pairwise
disjoint, and hence
\[
\rho_j(y)\le C''\sum_{V'}A(V')\,|x(y)|^{\frac2D-2}\le C''|x(y)|^{\frac2D-2}.
\]
Since $\frac2D-2>-2$, the right-hand side is integrable on $U$. This proves
\eqref{eq:dens}.

Let $m$ be a weak limit of the measures
$\frac1n\sum_{j=j_1}^{j_1+n-1}f^j_*A$. It is an invariant probability measure,
and $m\le H\cdot A$ by \eqref{eq:dens}. So $m$ is absolutely continuous.

\emph{Positivity.} Let $m$ be any absolutely continuous invariant probability measure, let $h$
be its density, and let $Y=\{h>0\}$. Since $m(\hC\setminus Y)=0$, also
$m(f^{-1}(\hC\setminus Y))=0$, and so $Y\setminus f^{-1}(Y)$ is a null set.
Lemma~\ref{L:spread} with $E_j=Y$ gives $A(Y)=1$.

(ii) Suppose $A(U)>0$. Since $f^j$ maps null sets to null sets and is surjective,
$U_j=f^{-1}(U_{j+1})$ up to null sets. Lemma~\ref{L:spread}, with
$E_0=U$ and $E_j=U_j$, gives $\limsup_jA(U_j)=1$, and hence $\limsup_jm(U_j)=1$. But
$m(U_j)=m(f^{-j}(U_j))=m(U)$ for all $j$. So $m(U)=1$ and $A(U)=1$ by
(i).

(i) \emph{Uniqueness.} If $m$ and $m'$ are two such measures, both are ergodic,
since invariant sets are tail sets. Both are equivalent to $A$, and hence to each other. Two
equivalent ergodic measures coincide.
\end{proof}

\subsection{The twisted transfer operators}

Fix $k\in\Z$. For $j\ge0$ and $z\in\C$ outside a finite set, let
\[
a_j(z):=\Big(\frac{(f^j)'(z)}{|(f^j)'(z)|}\Big)^{2k}=e^{2ik\arg(f^j)'(z)} .
\]
By the chain rule,
\begin{equation}\label{eq:cocycle}
a_{i+j}=a_i\cdot(a_j\circ f^i)\qquad(i,j\ge0).
\end{equation}
Let $\cH_j$ be the set of all functions of the form
$\overline{a_j}\cdot(\psi\circ f^j)$ with $\psi\in L^2(m)$. Since $m$ is
invariant, $\cH_j$ is a closed subspace of $L^2(m)$. By \eqref{eq:cocycle},
$\overline{a_{j+1}}\,(\psi\circ f^{j+1})
=\overline{a_j}\cdot\big(\overline{a_1}\,(\psi\circ f)\big)\circ f^j$, and thus
$\cH_{j+1}\subset\cH_j$. Let $\cH_\infty:=\bigcap_j\cH_j$.

\begin{lemma}\autolabel{L:Hinf}
\begin{itemize}
\item[(i)] If $k=0$, then $\cH_\infty$ consists of the constant functions.
\item[(ii)] If $\cH_\infty=\{0\}$, then
$\int\varphi\,a_j\,(\psi\circ f^j)\,dm\to0$ as $j\to\infty$ for all
$\varphi\in L^1(m)$ and $\psi\in L^\infty(m)$. If $k=0$, then these integrals tend to
$\int\varphi\,dm\int\psi\,dm$.
\end{itemize}
\end{lemma}

\begin{proof}
(i) If $k=0$ and $u\in\cH_\infty$, then the level sets
$\{\operatorname{Re}u>t\}$ and $\{\operatorname{Im}u>t\}$ satisfy the
hypothesis of Proposition~\ref{P:acim}(ii). So $u$ is constant almost
everywhere.

(ii) By density in $L^1(m)$ and since $|a_j|=1$, we may assume that $\varphi\in L^2(m)$. Let
$\Pi_j$ and $\Pi_\infty$ be the orthogonal projections of $L^2(m)$ onto
$\cH_j$ and $\cH_\infty$. The function
$\overline{a_j}\,(\overline\psi\circ f^j)$ belongs to $\cH_j$. Therefore
\[
\int\varphi\,a_j\,(\psi\circ f^j)\,dm
=\big\langle\varphi,\overline{a_j}\,(\overline\psi\circ f^j)\big\rangle
=\big\langle\Pi_j\varphi,\overline{a_j}\,(\overline\psi\circ f^j)\big\rangle .
\]
Since the spaces $\cH_j$ decrease, $\Pi_j\varphi\to\Pi_\infty\varphi$ in
$L^2(m)$, while
$\|\overline{a_j}(\overline\psi\circ f^j)\|_2=\|\psi\|_2$. If
$\cH_\infty=\{0\}$, the integrals tend to $0$. If $k=0$, then
$\Pi_\infty\varphi=\int\varphi\,dm$ by (i), and the integrals tend to
$\int\varphi\,dm\int\psi\,dm$.
\end{proof}

\subsection{Rigidity}

The following proposition is the main step. If $k=1$, a unimodular function $u$ with
$u=\overline{a_1}\,(u\circ f)$ is an $f$-invariant line field, and in this case the
statement goes back to Thurston and to McMullen \cite[\S3]{McM94}. We need
the statement for all $k\ne0$ and for sequences of functions instead of a
single invariant function.

\begin{proposition}\autolabel{P:rigid}
Let $k\neq0$. If $\cH_\infty\ne\{0\}$, then $f$ is a Latt\`es map.
\end{proposition}

\begin{proof}
\emph{Step 1: a sequence of unimodular functions.} Let $u\in\cH_\infty$, $u\ne0$. For
each $j\ge0$ there is $u_j\in L^2(m)$ with
$u=\overline{a_j}\,(u_j\circ f^j)$. Then $|u|=|u_j|\circ f^j$ for all $j$, so
$|u|$ is constant by Proposition~\ref{P:acim}(ii). We may assume that
$|u|=1$, and then $|u_j|=1$ almost everywhere. By \eqref{eq:cocycle},
$\overline{a_j}\,(u_j\circ f^j)=\overline{a_{j+1}}\,(u_{j+1}\circ f^{j+1})
=\overline{a_j}\cdot\big(\overline{a_1}\,(u_{j+1}\circ f)\big)\circ f^j$, and
hence
\begin{equation}\label{eq:uj}
u_j=\overline{a_1}\,(u_{j+1}\circ f),\qquad
u_j=\overline{a_i}\,(u_{j+i}\circ f^i)\qquad(i,j\ge0).
\end{equation}

\emph{Step 2: blow-up.} Let $z\in\C$ be a Lebesgue point of $u$ with $|u(z)|=1$
to which Lemma~\ref{L:blow} applies, and let $W=B(w_0,s)$, $j_r$ and $g_r$ be as
in that lemma. The univalent functions
$(g_r-g_r(w_0))/|g_r'(w_0)|$ on $B(w_0,5s)$ form a normal family. After passing
to a subsequence, they converge locally uniformly to a univalent function $G$.
For $w\in W$,
\[
u_{j_r}(w)=a_{j_r}(g_r(w))\,u(g_r(w))
=\Big(\frac{|g_r'(w)|}{g_r'(w)}\Big)^{2k}u(g_r(w)).
\]
By \eqref{eq:koebe} and the choice of $z$, $u\circ g_r\to u(z)$ in $L^1(W)$.
Hence
\begin{equation}\label{eq:limitW}
u_{j_r}\to u(z)\Big(\frac{|G'|}{G'}\Big)^{2k}\qquad\text{in }L^1(W).
\end{equation}
After passing to a further subsequence we may assume that for every $i\ge0$ the
sequence $(u_{j_r+i})_r$ converges to a function $v_i$ in the weak-$*$ topology of
$L^\infty(m)$. The map $v\mapsto\overline{a_i}\,(v\circ f^i)$ is weak-$*$
continuous on $L^\infty(m)$, because it is the adjoint of a bounded operator on $L^1(m)$. So
\eqref{eq:uj} yields
\begin{equation}\label{eq:vi}
v_0=\overline{a_i}\,(v_i\circ f^i)\qquad(i\ge0).
\end{equation}
By \eqref{eq:limitW}, $v_0=u(z)(|G'|/G')^{2k}$ on $W$. We multiply $G$
by a constant of modulus $1$ to achieve that
\begin{equation}\label{eq:v0}
v_0=\Big(\frac{|G'|}{G'}\Big)^{2k}\quad\text{a.e.\ on }W .
\end{equation}

\emph{Step 3: charts.} Let $O\subset\C$ be a domain and let $v\in L^\infty(m)$. We say
that a holomorphic function $\xi$ on $O$ without critical points is a
\emph{chart} for $v$ on $O$ if $v=(|\xi'|/\xi')^{2k}$ almost everywhere on
$O$. We use the following two facts.

(a) If $\xi_1$ and $\xi_2$ are charts for $v$ on the domain $O$, then
$\xi_1'=\lambda\xi_2'$ for some constant $\lambda\ne0$. Indeed, $(\xi_1'/\xi_2')^{2k}$ is
holomorphic without zeros on $O$, and it is positive. So it is constant.

(b) If $v=\overline{a_i}\,(v'\circ f^i)$ a.e.\ on $O$ and $b$ is an inverse
branch of $f^i$ on a domain $O'$ with $b(O')\subset O$, then, for every chart
$\xi$ for $v$ on $O$, the function $\xi\circ b$ is a chart for $v'$ on $O'$.
Indeed, on $O'$ we have $a_i\circ b=(|b'|/b')^{2k}$, and thus
$v'=(a_i\circ b)(v\circ b)=(|b'|/b')^{2k}(|\xi'\circ b|/\xi'\circ b)^{2k}$.

Let $i_0$ be as in \eqref{eq:onto} for the disk $W$, and fix $i\ge i_0$. By
\eqref{eq:v0}, $G$ is a chart for $v_0$ on $W$. Let $y\in\C\setminus P$. By
\eqref{eq:onto} there is $q\in W$ with $f^i(q)=y$, and $q$ is not a critical
point of $f^i$, because $y\notin P$. By \eqref{eq:vi} and (b) there is a chart
$\xi$ for $v_i$ near $y$. By (a), the function
\[
N_i:=\frac{\xi''}{\xi'}
\]
does not depend on the chart. So $N_i$ is a well-defined holomorphic function
on $\C\setminus P$.

\emph{Step 4: behaviour of $N_i$ at $P$.} Let $p\in P$. Choose
$q\in W$ with $f^i(q)=p$ and let $e:=\deg_{f^i}(q)$. We claim that
\begin{equation}\label{eq:Ni}
\begin{aligned}
N_i(y)&=\frac{e^{-1}-1}{y-p}+O(1)&&(y\to p),&&\text{if }p\ne\infty,\\
N_i(y)&=-\frac{1+e^{-1}}{y}+O(|y|^{-2})&&(y\to\infty),&&\text{if }p=\infty .
\end{aligned}
\end{equation}

Let $U'\subset W$ be a small neighbourhood of $q$ on which $f^i$ is conjugate to
$\zeta\mapsto\zeta^e$. Let $T\co U'\to U'$ be the conformal map corresponding to
$\zeta\mapsto e^{2\pi i/e}\zeta$. Then $f^i\circ T=f^i$. Differentiation gives
$((f^i)'\circ T)\,T'=(f^i)'$, and hence $a_i\circ T=a_i(|T'|/T')^{2k}$. With
\eqref{eq:vi} we get
\[
v_0\circ T=(\overline{a_i}\circ T)\,(v_i\circ f^i)
=\Big(\frac{T'}{|T'|}\Big)^{2k}v_0\qquad\text{on }U'.
\]
Together with \eqref{eq:v0} this shows that $G\circ T$ is a chart for $v_0$
on $U'$. By (a), $(G\circ T)'=\lambda G'$ for a constant $\lambda$. Evaluation at $q=T(q)$ gives
$\lambda=T'(q)=e^{2\pi i/e}$. Therefore the function $\eta:=G-G(q)$ satisfies
$\eta\circ T=\lambda\eta$, and $\eta^e$ is invariant under $T$. Hence
$\eta^e=\mathcal X\circ f^i$ for a holomorphic function $\mathcal X$ defined
near $p$. Since $\eta^e$ and $f^i-p$ (or $1/f^i$, if $p=\infty$) both vanish to
order $e$ at $q$, the function $\mathcal X$ has a simple zero at $p$.

Let $y\ne p$ be near $p$ and let $b$ be a branch of $f^{-i}$ near $y$ with
values in $U'$. By (b), $\eta\circ b$ is a chart for $v_i$, and it is a branch
of $\mathcal X^{1/e}$. So
\[
N_i=\big(\log(\mathcal X^{1/e})'\big)'
=\Big(\frac1e-1\Big)\frac{\mathcal X'}{\mathcal X}
+\frac{\mathcal X''}{\mathcal X'} .
\]
If $p\ne\infty$, the last term is bounded near $p$ and
$\mathcal X'/\mathcal X=1/(y-p)+O(1)$. If $p=\infty$, then
$\mathcal X(y)=c_1/y+O(y^{-2})$ with $c_1\ne0$. So
$\mathcal X'/\mathcal X=-1/y+O(y^{-2})$ and
$\mathcal X''/\mathcal X'=-2/y+O(y^{-2})$. This proves \eqref{eq:Ni}.

\emph{Step 5: the functions $\nu_i$.} By \eqref{eq:Ni}, the number
$e=\deg_{f^i}(q)$ depends only on $i$ and $p$, not on the choice of
$q\in W\cap f^{-i}(p)$. For $y\in\hC\setminus P$ and $q\in W\cap f^{-i}(y)$ we
have $\deg_{f^i}(q)=1$. So for $i\ge i_0$ there is a well-defined function
\[
\nu_i\co\hC\to\{1,\dots,D\},\qquad \nu_i(y):=\deg_{f^i}(q)\quad\text{for any }
q\in W\cap f^{-i}(y),
\]
and $\nu_i=1$ outside $P$. By \eqref{eq:Ni}, $N_i$ is a rational function with at most simple poles in $\C$,
and it vanishes at $\infty$. Comparing the coefficient of $1/y$ at $\infty$
with the sum of the residues in $\C$ we obtain
\[
\sum_{p\in P\setminus\{\infty\}}\Big(\frac1{\nu_i(p)}-1\Big)
=-1-\frac1{\nu_i(\infty)},
\qquad\text{that is,}\qquad
\sum_{p\in P}\Big(1-\frac1{\nu_i(p)}\Big)=2 .
\]

\emph{Step 6: conclusion.} Let $i\ge i_0$ and $y\in\hC$, and let $q\in W$ with
$f^i(q)=y$. Then $f^{i+1}(q)=f(y)$ and
$\deg_{f^{i+1}}(q)=\deg_f(y)\deg_{f^i}(q)$. Hence
$\nu_{i+1}(f(y))=\deg_f(y)\,\nu_i(y)$, and by induction
\[
\nu_{i+l}(f^l(y))=\deg_{f^l}(y)\,\nu_i(y)\qquad(l\ge0).
\]
There are only finitely many functions $\hC\to\{1,\dots,D\}$ that are equal to
$1$ outside the finite set $P$. So $\nu_i=\nu_{i+l}=:\nu$ for some $i\ge i_0$
and $l\ge1$. Let $F=f^l$. Then $\nu(F(y))=\deg_F(y)\nu(y)$ for all $y$, and by
iteration $\deg_{F^n}(q)$ divides $\nu(p)$ whenever $F^n(q)=p$. Consequently
$\alpha_F(p)$ divides $\nu(p)$ for all $p$. Since $\alpha_f=\alpha_F$
\cite[Proposition~2.16]{BM17},
\[
\chi(f)=2-\sum_{p\in P}\Big(1-\frac1{\alpha_f(p)}\Big)
\ge2-\sum_{p\in P}\Big(1-\frac1{\nu(p)}\Big)=0 .
\]
As $\chi(f)\le0$ always \cite[Proposition~2.12]{BM17}, $\chi(f)=0$, and $f$ is a
Latt\`es map.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{T:equid}]
The measure $m$ is given by Proposition~\ref{P:acim}. Let $h$ be its density,
which is positive almost everywhere. If $\varphi\in L^1(A)$, then
$\varphi/h\in L^1(m)$ and $\int\varphi\,\Psi\,dA=\int(\varphi/h)\Psi\,dm$ for all bounded
$\Psi$. If $f$ is not a Latt\`es map and $k\ne0$, then $\cH_\infty=\{0\}$ by
Proposition~\ref{P:rigid}, and \eqref{eq:twist} follows from
Lemma~\ref{L:Hinf}(ii).

For the second statement let $\varphi$ be the density of $\one_S\cdot\area$
with respect to $A$ and let $\psi=\one_Q$. If $t(\alpha)=\sum_kc_ke^{2ik\alpha}$
is a trigonometric polynomial on $\R/\pi\Z$, then \eqref{eq:twist} and
Lemma~\ref{L:Hinf}(ii) for $k=0$ give
\[
\int_S(\one_Q\circ f^j)\,t(\arg(f^j)')\,dA_{\rm euc}\longrightarrow
c_0\,m(Q)\area(S),\quad c_0=\frac1\pi\int_0^\pi t(\alpha)\,d\alpha ,
\]
where $A_{\rm euc}$ is Euclidean area.
By Weierstrass's theorem this extends to continuous $t$. Approximating
$\one_I$ from above and from below by continuous functions we obtain
\eqref{eq:equid}.
\end{proof}

\section{Proof of Theorem~\ref{T:hom}}\label{S:proof}

Suppose that $f$ is not a Latt\`es map. Let $(H_i)_{i\ge0}$ be a limit family,
and let $K^*$ be defined by
\eqref{eq:Kstar}. By Corollary~\ref{C:Kstar} it suffices to show that $K^*=1$.
We assume that $K^*>1$ and derive a contradiction. The constants are chosen in
the following order.

\smallskip
\emph{A small square.} Let $\phi_0$ and $\eps_1$ be the constants of
Lemma~\ref{L:ED2p} for $K=K^*$. Fix $w_\flat\in\C\setminus P$ and $\rho>0$ with
$B(w_\flat,4\rho)\cap P=\emptyset$, and put $B:=B(w_\flat,2\rho)$. By the Koebe
distortion theorem there is a closed square $Q_\flat\subset B$ centred at
$w_\flat$, so small that for every univalent function $g$ on $B$ and all
$w,w'\in Q_\flat$
\begin{equation}\label{eq:flat}
|\arg g'(w)-\arg g'(w')|\le\tfrac14\phi_0\ (\mathrm{mod}\ \pi),\qquad
|g'(w)|^2\le2|g'(w')|^2 .
\end{equation}
Choose one of the two markings of $Q_\flat$, and denote the resulting marked
square again by $Q_\flat$, and the other one by $Q_\flat^\circ$. Put
\[
c:=\frac{\phi_0}{8\pi}\,m(Q_\flat).
\]
This is a positive number by Proposition~\ref{P:acim}(i).

\smallskip
\emph{A nearly extremal square.} By the definition of $K^*$ there are
$i\ge0$ and $S\in\cS$ such that
\begin{equation}\label{eq:p}
p:=\PP\Big(R_{H_i}(S)>K^*-\frac{\eps_1c}4\Big)>0 .
\end{equation}
Let $\theta$ be the direction of $S$, and let $S'\subset S$ be the concentric
square of half the side length.

\smallskip
\emph{Preimages of the small square.} Let $j\ge0$. The product of
$R_{H_{i+j}}(Q_\flat)$ and $R_{H_{i+j}}(Q_\flat^\circ)$ is $1$ by
\eqref{eq:dual}. So there is $Q_j\in\{Q_\flat,Q_\flat^\circ\}$ with
\begin{equation}\label{eq:half}
\PP\big(R_{H_{i+j}}(Q_j)\le1\big)\ge\tfrac12 .
\end{equation}
Let $\beta_j$ be the direction of $Q_j$, which takes at most two values. Let
$\cG_j$ be the set of all branches $g$ of $f^{-j}$ on $B$ such that
$g(B)\subset\inte S$ and
\begin{equation}\label{eq:aligned}
\arg g'(w)+\beta_j-\theta\in[-\phi_0,\phi_0]\ (\mathrm{mod}\ \pi)\qquad
\text{for all }w\in Q_\flat .
\end{equation}
For $g\in\cG_j$ put $T_g:=g(Q_j)$. These quadrilaterals are pairwise disjoint,
because different branches have disjoint images. By \eqref{eq:flat} and
\eqref{eq:aligned} they satisfy conditions (a) and (b) of Lemma~\ref{L:ED2p}
with respect to $S$. By Lemma~\ref{L:pull}(ii), applied to
$V=B(w_\flat,4\rho)$ and to the closure of $B$, the maximum of $\diam g(B)$ over
all branches $g$ of $f^{-j}$ on $B$ with $g(B)\cap S\ne\emptyset$ tends to $0$
as $j\to\infty$.

Let $I_j\subset\R/\pi\Z$ be the arc of length $\phi_0$ centred at
$\beta_j-\theta$. Suppose that $z\in S'$, $f^j(z)\in Q_\flat$ and
$\arg(f^j)'(z)\in I_j$. Let $g$ be the branch of $f^{-j}$ on $B$ with
$g(f^j(z))=z$. Then $\arg g'(f^j(z))=-\arg(f^j)'(z)$, and by \eqref{eq:flat} the
left-hand side of \eqref{eq:aligned} is at most
$\frac12\phi_0+\frac14\phi_0$ in absolute value for all $w\in Q_\flat$. If $j$
is large, then also $g(B)\subset\inte S$. So $g\in\cG_j$ and $z\in T_g$. We now
apply Theorem~\ref{T:equid} to $S'$, $Q_\flat$ and the at most two arcs that
occur among the $I_j$. We obtain
\[
\liminf_{j\to\infty}\sum_{g\in\cG_j}\area T_g\ge
\frac{\phi_0}\pi\,m(Q_\flat)\area(S')=2c\area S .
\]
So $\sum_{g\in\cG_j}\area T_g\ge c\area S$ for all large $j$.

\smallskip
\emph{Many preimages are not stretched.} Consider the random variable
\[
Y_j:=\sum_{g\in\cG_j}\area(T_g)\,\one\{R_{H_i}(T_g)\le1\}.
\]
By property (T) of Proposition~\ref{L:family}, with $V=B$, the variable
$R_{H_i}(T_g)$ has the same law as $R_{H_{i+j}}(Q_j)$. This is the only relation
between $H_i$ and $H_{i+j}$ that we use. With \eqref{eq:half} we
get $\EE Y_j\ge\frac c2\area S$ for large $j$. By property (I) the summands of
$Y_j$ are independent. Therefore
\[
\Var Y_j\le\sum_{g\in\cG_j}(\area T_g)^2\le\area S\cdot\max_{g\in\cG_j}\area T_g
\longrightarrow0 .
\]
By Chebyshev's inequality,
$\PP\big(Y_j\ge\frac c4\area S\big)\to1$ as $j\to\infty$.

\smallskip
\emph{Contradiction.} Fix $j$ with
$\PP(Y_j\ge\frac c4\area S)>1-\frac p2$. By \eqref{eq:p} and
Corollary~\ref{C:Kstar}, with probability at least $\frac p2$ the following
three statements hold simultaneously:
\begin{itemize}
\item $H_i$ is $K^*$-quasiconformal;
\item $R_{H_i}(S)>K^*-\frac14\eps_1c$;
\item the quadrilaterals $T_g$, $g\in\cG_j$, with $R_{H_i}(T_g)\le1$ have
total area at least $\frac c4\area S$.
\end{itemize}
But then Lemma~\ref{L:ED2p}, applied with $K=K^*$ to $\Phi=H_i|_S$ and to these
quadrilaterals, yields $R_{H_i}(S)\le K^*-\frac14\eps_1c$. This is a
contradiction. Hence $K^*=1$, and Theorem~\ref{T:hom} is proved. By
Lemma~\ref{L:red}, Theorem~\ref{T:Main} follows as well. \qed

\section{Latt\`es maps}\label{S:sharp}

Let $\tau$ be a point of the upper half-plane, let $\Lambda=\Z+\tau\Z$, and let
$\wp$ be the Weierstrass function of $\Lambda$. Put $e_1:=\wp(\frac12)$,
$e_2:=\wp(\frac\tau2)$ and $e_3:=\wp(\frac{1+\tau}2)$. These numbers are
distinct. We define
\[
\Theta_\tau:=\frac{\wp-e_1}{e_2-e_1}\co\C\to\hC,\qquad
\ell(\tau):=\Theta_\tau\Big(\frac{1+\tau}2\Big)=\frac{e_3-e_1}{e_2-e_1} .
\]

\begin{lemma}[The quotient map and the doubling map]\autolabel{L:theta}
\begin{itemize}
\item[(i)] $\Theta_\tau$ is holomorphic and surjective, and
$\Theta_\tau(w)=\Theta_\tau(w')$ if and only if $w'=\pm w+\lambda$ for some
$\lambda\in\Lambda$. Its local degree is $2$ at the points of $\frac12\Lambda$ and
$1$ elsewhere. Moreover $\Theta_\tau(0)=\infty$, $\Theta_\tau(\frac12)=0$ and
$\Theta_\tau(\frac\tau2)=1$.
\item[(ii)] There is a unique map $f_\tau\co\hC\to\hC$ with
$f_\tau(\Theta_\tau(w))=\Theta_\tau(2w)$ for all $w\in\C$. It is a rational map
of degree $4$.
\item[(iii)] The postcritical set of $f_\tau$ is
$P=\Theta_\tau(\frac12\Lambda)=\{\infty,0,1,\ell(\tau)\}$, which has four
elements, and $f_\tau$ has no periodic critical points. Moreover
$\alpha_{f_\tau}=2$ on $P$. In particular, $f_\tau$ is a Latt\`es map and
$J(f_\tau)=\hC$.
\item[(iv)] The function $\ell$ is holomorphic and locally injective on the upper
half-plane.
\end{itemize}
\end{lemma}

\begin{proof}
(i) The function $\wp$ is even, and it induces a holomorphic map
$\C/\Lambda\to\hC$ of degree $2$. So it is surjective, and $\wp(w)=\wp(w')$ if and
only if $w'\in\pm w+\Lambda$. The two points $\pm w$ of $\C/\Lambda$ coincide if and only if
$w\in\frac12\Lambda$, and these are the points where the local degree is $2$. This
also shows that $e_1,e_2,e_3$ are distinct. The special values are clear.

(ii) If $w'=\pm w+\lambda$, then $2w'=\pm2w+2\lambda$. So $f_\tau$ is well defined and
unique, and it is continuous, since $\Theta_\tau$ is open. Outside the finite set
$\Theta_\tau(\frac12\Lambda)$ it is holomorphic, because $\Theta_\tau$ has local
holomorphic inverses there. The exceptional points are removable by continuity, so $f_\tau$ is
rational. Let $w\in\C\setminus\frac12\Lambda$. The points $u$ with
$f_\tau(\Theta_\tau(u))=\Theta_\tau(w)$ are the points
$\pm(\frac w2+\frac\lambda2)$ with $\lambda\in\Lambda$. They have exactly four images
under $\Theta_\tau$, one for each class $\lambda\in\Lambda/2\Lambda$. So
$f_\tau$ has degree $4$.

(iii) Comparing local degrees in $f_\tau^n\circ\Theta_\tau(w)=\Theta_\tau(2^nw)$ we
get
\begin{equation}\label{eq:degtheta}
\deg_{f_\tau^n}(\Theta_\tau(w))\,\deg_{\Theta_\tau}(w)=\deg_{\Theta_\tau}(2^nw)
\qquad(w\in\C,\ n\ge1).
\end{equation}
For $n=1$ this shows that the critical points of $f_\tau$ are the points
$\Theta_\tau(w)$ with $w\in\frac14\Lambda\setminus\frac12\Lambda$. Their images
are the points of $\Theta_\tau(\frac12\Lambda\setminus\Lambda)=\{0,1,\ell(\tau)\}$,
and $f_\tau$ maps $\Theta_\tau(\frac12\Lambda)$ to $\Theta_\tau(0)=\infty$. This
gives the formula for $P$. Since $f_\tau(P)\subset P$ and no critical point lies in
$P$, there are no periodic critical points. By \cite[Proposition~2.3]{BM17},
$J(f_\tau)=\hC$. By \eqref{eq:degtheta}, $\deg_{f_\tau^n}\le2$. Let $p=\Theta_\tau(v)$ with
$v\in\frac12\Lambda$. If $v\notin\Lambda$, then
$q=\Theta_\tau(\frac v2)$ satisfies $f_\tau(q)=p$ and $\deg_{f_\tau}(q)=2$. If
$v\in\Lambda$, then $p=\infty$, and $q=\Theta_\tau(\frac14)$ satisfies
$f_\tau^2(q)=\Theta_\tau(1)=p$ and $\deg_{f_\tau^2}(q)=2$. So $\alpha_{f_\tau}(p)=2$
for all $p\in P$, and $\chi(f_\tau)=2-4\cdot\frac12=0$.

(iv) We have $\ell=1-\lambda$, where $\lambda=(e_3-e_2)/(e_1-e_2)$ is the
classical elliptic modular function. It is a holomorphic covering map of the upper
half-plane onto $\C\setminus\{0,1\}$ \cite[Ch.~7]{AhlCA}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{P:sharp}]
Let $f=f_\tau$ be the Latt\`es map of Lemma~\ref{L:theta}.

The parallelogram with vertices $0,\frac12,\frac{1+\tau}2,\frac\tau2$ is mapped
by $\Theta_\tau$ homeomorphically onto its image, and the image of its boundary
is a Jordan curve $\mathcal C$ containing $P$. It is the image under
$\Theta_\tau$ of the lines $\R$, $\frac\tau2+\R$, $\tau\R$ and $\frac12+\tau\R$
and their translates by $\Lambda$. Multiplication by $2$ maps this collection of lines into itself. So
$f(\mathcal C)\subset\mathcal C$.

Let $0<k<1$. The constant Beltrami coefficient $k$ on $\C$ is invariant under
the maps $w\mapsto\pm w+\lambda$, $\lambda\in\Lambda$, and under $w\mapsto2w$.
So there is $\mu\in\cM(\hC)$ with $\Theta_\tau^*\mu=k$, and
$f^*\mu=\mu$. Let $\lambda_b$ and $\lambda_w$ be the point masses at
$\mu|_{X_b}$ and $\mu|_{X_w}$. Then $\mu_n=(f^n)^*\mu=\mu$ for all $n$, and
$h_n=h$ is the normalized solution for $\mu$. The map
$\tilde f:=h\circ f\circ h^{-1}$ is rational, because $f^*\mu=\mu$.

We compute $h$. The map $T(w)=(w+k\bar w)/(1+k)$ has dilatation $k$. It maps
$\Lambda$ onto $\Lambda'=\Z+\tau'\Z$ with
$\tau'=(\tau+k\bar\tau)/(1+k)$. So $T$ descends to a quasiconformal map
$\hat h$ with
$\hat h\circ\Theta_\tau=\Theta_{\tau'}\circ T$ and dilatation $\mu$. Since
$T(0)=0$, $T(\frac12)=\frac12$ and $T(\frac\tau2)=\frac{\tau'}2$, the map
$\hat h$ fixes $\infty,0,1$, and $\hat h=h$. Moreover,
$h(\ell(\tau))=\ell(\tau')$. For small $k>0$ the point $\tau'\neq\tau$ is close
to $\tau$, and therefore $\ell(\tau')\ne\ell(\tau)$. So $h\ne\id$, and the
postcritical set $h(P)=\{\infty,0,1,\ell(\tau')\}$ of $\tilde f$ is different
from $P$. Hence $\tilde f\ne f$.
\end{proof}

Theorem~\ref{T:equid} fails for these maps as well.

\begin{proposition}[Failure of equidistribution]\autolabel{R:lattes}
Let $f=f_\tau$ be the map of Lemma~\ref{L:theta}. There is a measurable function
$u\co\hC\to\C$ with $|u|=1$ almost everywhere such that
\begin{equation}\label{eq:uinv}
u\circ f^j=e^{2i\arg(f^j)'}\,u\quad\text{almost everywhere, for all }j\ge0 .
\end{equation}
Consequently, for $\varphi=u$, $\psi=\overline u$ and $k=1$ the integrals in
\eqref{eq:twist} are equal to $1$ for all $j$.
\end{proposition}

\begin{proof}
Let $w\in\C\setminus\frac12\Lambda$. Then $\Theta_\tau(w)\in\C$ and
$\Theta_\tau'(w)\ne0$. We define
\[
u(\Theta_\tau(w)):=\Big(\frac{\Theta_\tau'(w)}{|\Theta_\tau'(w)|}\Big)^2 .
\]
Differentiating $\Theta_\tau(\pm w+\lambda)=\Theta_\tau(w)$ we get
$\Theta_\tau'(\pm w+\lambda)=\pm\Theta_\tau'(w)$ for $\lambda\in\Lambda$. So $u$ is
well defined on $\hC\setminus P$, and it is continuous there. Let
$2^jw\notin\frac12\Lambda$ and $z=\Theta_\tau(w)$; this excludes only finitely many
points $z$. Differentiating $f^j(\Theta_\tau(w))=\Theta_\tau(2^jw)$ we
obtain
\[
(f^j)'(z)\,\Theta_\tau'(w)=2^j\,\Theta_\tau'(2^jw).
\]
Dividing by the absolute values and squaring we get
$e^{2i\arg(f^j)'(z)}u(z)=u(f^j(z))$, which is \eqref{eq:uinv}. Hence
\[
\int u\cdot(\overline u\circ f^j)\,e^{2i\arg(f^j)'}\,dA
=\int u\,\overline u\,dA=1 .\qedhere
\]
\end{proof}

\appendix
\section{Results quoted from the literature}\label{S:quoted}

For the convenience of the reader we list the results that are used without
proof, together with the places where they are used.

\begin{itemize}
\item \emph{Quasiconformal maps.} The analytic properties (Q1), the measurable
Riemann mapping theorem and the continuous dependence on the coefficient (Q2),
the quasi-invariance of the modulus (Q3) and Fuglede's theorem (Q4), all stated in
Section~\ref{SS:qc}. The metric definition of quasiconformality for
orientation-preserving homeomorphisms \cite[Ch.~IV]{LV}, \cite[\S34]{Va}, used in
Lemma~\ref{L:cpt}(ii).
\item \emph{Moduli.} The basic properties of moduli of quadrilaterals and rings,
stated after Definitions~\ref{D:quad} and \ref{D:ring}; the formula for the modulus
of a half-plane with four marked points, and Rad\'o's theorem
\cite[Theorem~2.11]{Pom}, both used in Lemma~\ref{L:crit}(i); Teichm\"uller's
theorem on the extremal ring \cite[Ch.~II]{LV}, used in Lemma~\ref{L:ring}(ii).
\item \emph{Univalent functions.} The Koebe distortion theorem
\cite[Theorem~1.3]{Pom}, used in Sections~\ref{S:equid} and \ref{S:proof}.
\item \emph{Expanding Thurston maps.} From \cite{BM17}: the characterization of
expanding maps (Proposition~2.3); $\chi(f)\le0$ (Proposition~2.12) and
$\alpha_{f^n}=\alpha_f$ (Proposition~2.16), used in
Proposition~\ref{P:rigid} and Corollary~\ref{C:iterate}; the structure of tiles
and their vertices (Proposition~5.16, Lemma~5.28, Proposition~12.5); the
shrinking of tiles (Lemma~6.2); and the visual metric (Proposition~8.4 and
Lemma~18.10), used only in Lemma~\ref{L:geom} together with
\cite[Corollary~11.5]{Hei}.
\item \emph{Rational maps.} From \cite{Mil}: cycles of a postcritically
finite rational map are repelling or superattracting (\S14), and Koenigs'
linearization theorem (\S8), both used in Lemma~\ref{L:blow}; iterated images of
an open set that meets the Julia set eventually cover it (\S14), used in
\eqref{eq:onto}.
\item \emph{Probability.} The theorems of Prokhorov and Skorokhod \cite{Bil}, used in
Proposition~\ref{L:family}.
\item \emph{Elliptic functions.} The covering property of the modular function
\cite[Ch.~7]{AhlCA}, used in Lemma~\ref{L:theta}(iv).
\end{itemize}


\begin{thebibliography}{ARST22}

\bibitem[Ahl06]{Ahl} L.~V.~Ahlfors, \emph{Lectures on quasiconformal
mappings}, 2nd ed., Univ. Lecture Ser.\ 38, Amer.\ Math.\ Soc., Providence,
RI, 2006.

\bibitem[Ahl79]{AhlCA} L.~V.~Ahlfors, \emph{Complex analysis}, 3rd ed.,
McGraw-Hill, New York, 1979.

\bibitem[ARST22]{ARST} K.~Astala, S.~Rohde, E.~Saksman, T.~Tao,
\emph{Homogenization of iterated singular integrals with applications to
random quasiconformal maps}, Rev.\ Mat.\ Iberoam.\ 38 (2022), no.~7,
2285--2336.

\bibitem[Bar99]{Bar} J.~A.~Barnes, \emph{Conservative exact rational maps of
the sphere}, J.\ Math.\ Anal.\ Appl.\ 230 (1999), no.~2, 350--374.

\bibitem[Bil99]{Bil} P.~Billingsley, \emph{Convergence of probability
measures}, 2nd ed., Wiley, New York, 1999.

\bibitem[BM17]{BM17} M.~Bonk, D.~Meyer, \emph{Expanding Thurston maps}, Math.\
Surveys Monogr.\ 225, Amer.\ Math.\ Soc., Providence, RI, 2017.

\bibitem[GPS90]{GPS} P.~Grzegorczyk, F.~Przytycki, W.~Szlenk, \emph{On
iterations of Misiurewicz's rational maps on the Riemann sphere}, Ann.\ Inst.\
H.\ Poincar\'e Phys.\ Th\'eor.\ 53 (1990), no.~4, 431--444.

\bibitem[Hei01]{Hei} J.~Heinonen, \emph{Lectures on analysis on metric
spaces}, Universitext, Springer, New York, 2001.

\bibitem[IM23]{IM23} O.~Ivrii, V.~Markovi\'c, \emph{Homogenization of random
quasiconformal mappings and random Delauney triangulations}, J.\ Differential
Geom.\ 124 (2023), no.~3, 523--551.

\bibitem[LV73]{LV} O.~Lehto, K.~I.~Virtanen, \emph{Quasiconformal mappings in
the plane}, 2nd ed., Springer, New York--Heidelberg, 1973.

\bibitem[Lyu83]{Lyu} M.~Yu.~Lyubich, \emph{Typical behavior of trajectories of
the rational mapping of a sphere}, Dokl.\ Akad.\ Nauk SSSR 268 (1983), no.~1,
29--32 (Russian); English transl., Soviet Math.\ Dokl.\ 27 (1983), no.~1,
22--25.

\bibitem[McM94]{McM94} C.~T.~McMullen, \emph{Complex dynamics and
renormalization}, Ann.\ of Math.\ Stud.\ 135, Princeton Univ.\ Press,
Princeton, NJ, 1994.

\bibitem[Mil06a]{Mil} J.~Milnor, \emph{Dynamics in one complex variable}, 3rd
ed., Ann.\ of Math.\ Stud.\ 160, Princeton Univ.\ Press, Princeton, NJ, 2006.

\bibitem[Mil06b]{Mil06} J.~Milnor, \emph{On Latt\`es maps}, in: Dynamics on
the Riemann sphere, Eur.\ Math.\ Soc., Z\"urich, 2006, 9--43.

\bibitem[Pom92]{Pom} Ch.~Pommerenke, \emph{Boundary behaviour of conformal
maps}, Grundlehren Math.\ Wiss.\ 299, Springer, Berlin, 1992.

\bibitem[Ree86]{Rees} M.~Rees, \emph{Positive measure sets of ergodic rational
maps}, Ann.\ Sci.\ \'Ecole Norm.\ Sup.\ (4) 19 (1986), no.~3, 383--407.

\bibitem[V\"ai71]{Va} J.~V\"ais\"al\"a, \emph{Lectures on $n$-dimensional
quasiconformal mappings}, Lecture Notes in Math.\ 229, Springer, Berlin--New
York, 1971.

\bibitem[Zdu90]{Zdu} A.~Zdunik, \emph{Parabolic orbifolds and the dimension of
the maximal measure for rational maps}, Invent.\ Math.\ 99 (1990), no.~3,
627--649.

\end{thebibliography}
\end{document}